\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=26mm,bottom=27mm]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={A product criterion for ordinary correlations of multiplicative functions},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\theoremstyle{definition}
\newtheorem{defn}[thm]{Definition}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}

\newcommand{\N}{\mathbb N}
\newcommand{\D}{\mathbb D}

\newcommand{\Q}{\mathbb Q}
\newcommand{\T}{\mathbb T}

\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\subsect}[1]{\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\abs}[1]{\left|#1\right|}

\newcommand{\cP}{\mathcal P}
\newcommand{\cD}{\mathcal D}
\newcommand{\cM}{\mathcal M}

\newcommand{\bZ}{\widehat{\Z}}

\newcommand{\conj}{\mathcal C}
\DeclareMathOperator{\supp}{supp}

\newcommand{\ph}{\operatorname{ph}}
\newcommand{\Gr}{\mathcal G}

\newcommand{\cU}{\mathcal U}

\newcommand{\unit}{\widehat{\Z}^{\times}}

\begin{document}
\begin{center}
{\LARGE\bfseries A product criterion for ordinary correlations\\[3pt]
of multiplicative functions\par}
\vspace{12pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}

\begin{abstract}
Can a multiplicative correlation persist when each factor is
allowed a separate weight on its large prime factors? We propose
an unconditional criterion for ordinary averages along fixed affine
forms of positive slope with distinct roots. The weights may read
the entire part of each argument supported on primes above a
threshold tending to infinity at any rate. A correlation bounded
away from zero along a subsequence forces the product of the
multiplicative functions to lie at finite pretentious distance
from a fixed twisted Dirichlet character. In logarithmic averages
the twist must be trivial. For thresholds at most
a fixed power of the logarithm, this condition and local
nonvanishing suffice to construct such weights on the whole
dyadic interval as soon as there are two or more sites. Our proof uses a version of Vojdanovski's recovery
argument. We compare two dilations with a common prime factor.
This cancels an unknown phase at that prime. A bound for the
expected greatest common divisor of two independent samples
allows us to test even slowly divergent pretentious distances.
As an application, at the logarithmic threshold one bit per
site recovers all Liouville signs up to a common sign with
probability tending to one. With any bounded message sizes the
probability of exact recovery is at most one half in the limit.
\end{abstract}

\setcounter{tocdepth}{1}
\tableofcontents
\section{What separate weights can detect}\label{sec:question}

For a positive integer $a$, erase all prime factors at most $\log X$,
with their multiplicities. Suppose that one observer sees what remains
of $n$ and another sees what remains of $n+1$, for $n$ uniform in
$[X,2X]\cap\Z$. Can they tell whether the two Liouville signs
are equal?

Each observer can send just one bit and the two bits together
give the right answer with probability $1-o(1)$. Yet even with a
large fixed number of bits they cannot determine the first sign
with probability exceeding $1/2+o(1)$. The same distinction occurs
for any fixed number of sites. For example, one bit from each of
\[
                         n,\quad n+1,\quad 3n+1,\quad 3n+2
\]
suffices to predict the product of the four signs. With bounded
message sizes one cannot predict the product of the first three
with a limiting advantage, even using all four messages.
This question involves weights that can change at every cutoff.
Ordinary Chowla cancellation for fixed shifts alone gives no
estimate for these weights.

\subsection{An obstruction on the primes}

Write $\D=\{z\in\C:|z|\le1\}$, $\T=\{z\in\C:|z|=1\}$, and
\[
 R_y(a)=\prod_{p>y}p^{v_p(a)},\qquad S_y(a)=a/R_y(a).
\]
Throughout, $p$ denotes a prime unless we explicitly extend a
sum to integers. Fix $k\ge1$ and integral forms
\[
 L_j(n)=a_j n+b_j,\qquad a_j>0,\qquad
 a_i b_j\ne a_j b_i\quad(i\ne j).
\]
In sums involving all the forms, omit any term with some
$L_j(n)\le0$. Fix $C>0$ and a positive integer $m$.
For each $X$ take an interval $I\subset[1,CX]$, an $m$-periodic
weight $w\colon\Z\to\D$, thresholds $y_j=y_j(X)\ge2$, and arbitrary
$B_j\colon\N\to\D$. The correlation is
\begin{equation}\label{eq:corr}
 \frac1X\sum_{n\in I\cap\Z} w(n)
      \prod_{j=1}^k g_j(L_j(n))B_j(R_{y_j}(L_j(n))).
\end{equation}
Here $g_j\colon\N\to\D$ are multiplicative, so $g_j(1)=1$
and products are respected on coprime arguments. The $B_j$ have
no multiplicativity requirement. A single weight on the tuple
$(R_{y_j}(L_j(n)))_{j=1}^k$ would be a different question.

Say that data $\gamma(p)\in\D$ on the primes are \emph{pretentious}
if there are a Dirichlet character $\chi$ and $t_0\in\R$ such that
\begin{equation}\label{eq:pret}
 \sum_p \frac{1-\Re\big(\gamma(p)\overline{\chi(p)}p^{-it_0}\big)}p
                  <\infty .
\end{equation}
In this definition the character and the real number are fixed.

\begin{thm}[Necessary condition]\label{thm:main}
Suppose $\min_j y_j\to\infty$. If the product
$\gamma(p)=\prod_j g_j(p)$ is nonpretentious, then
\eqref{eq:corr} is $o(1)$, uniformly in $I,w,B_1,\ldots,B_k$.
The same holds on any sequence $X\to\infty$ for multiplicative
functions $g_{j,X}$ with limits $\gamma_j(p)$ at each fixed
prime, provided $\prod_j\gamma_j(p)$ is nonpretentious.
\end{thm}

In particular the conclusion holds at all cutoffs with $B_j=1$.
The theorem is qualitative. We impose no relation between the
rates at which $X$ and the thresholds go to infinity. In the
version with varying functions the estimate may depend on the
sequence of functions. No hypothesis on zeros of $L$-functions
is used.

For the converse we need to rule out local zeros. The condition is
that for each prime $p$ there be some integer $n_p$ for which
the forms are nonzero and
\begin{equation}\label{eq:local}
                 \prod_j g_j(p^{v_p(L_j(n_p))})\ne0.
\end{equation}
For instance, if both functions on $n,n+1$ vanish on even
integers then every term vanishes.

\begin{thm}[Criterion for the existence of weights]\label{thm:converse}
Let the $g_j$ be fixed and let $\min_j y_j\to\infty$ with
$\max_j y_j\le(\log X)^K$ for a fixed $K>0$.
The following are equivalent.
\begin{enumerate}
 \item The product on the primes satisfies \eqref{eq:pret}
 and the local condition \eqref{eq:local} holds at every prime.
 \item For some $C,m$ and choices of $I,w,B_j$, the modulus
 of \eqref{eq:corr} has positive limit superior.
 \item There is a constant $\delta>0$ such that for all
 large $X$ the modulus of \eqref{eq:corr} is at least $\delta$
 for some unit-modulus $B_j$, with $I=[X,2X]$ and $w=1$
 if $k\ge2$. For $k=1$ we allow $w$ to be the indicator
 of a fixed residue class.
\end{enumerate}
\end{thm}

Why should two sites be different from one? At two sites we
can vary the characters used in the construction while
keeping their product fixed. A character of the ratio
$L_1(n)/L_k(n)$ splits into two such factors and the ratio
determines $n$. This allows us to avoid cancellation at
the exceptional primes without restricting $n$ to a progression.

The converse allows us to \emph{choose} the separate weights. The product
of two copies of the Liouville function $\lambda(a)=(-1)^{\Omega(a)}$
at the same prime is one. With $w=B_1=B_2=1$ the
correlation at $n,n+1$ tends to zero \cite[Theorem 1.1]{OAI7}.
Here $\Omega$ counts prime factors with multiplicity.

\subsection{The height in a logarithmic average}

For $1\le U<X$ put $H=H(U,X)=\sum_{U<n\le X}1/n$.
For a fixed $\tau\in\R$ consider
\begin{equation}\label{eq:harmonic}
 \frac1H\sum_{U<n\le X} \frac{w(n)n^{i\tau}}n
          \prod_{j=1}^k g_j(L_j(n))B_j(R_{y_j}(L_j(n))).
\end{equation}

\begin{thm}[Moving windows]\label{thm:harmonic}
Suppose $\min_j y_j\to\infty$ and $X/U\to\infty$. If the
modulus of \eqref{eq:harmonic} has positive limit superior,
then \eqref{eq:pret} holds with $t_0=-\tau$. This is also
true with the varying functions and product of prime limits
of Theorem~\ref{thm:main}.

Conversely, suppose the functions are fixed, \eqref{eq:local}
holds, and \eqref{eq:pret} holds with $t_0=-\tau$.
If $\max_j y_j\le(\log X)^K$ for fixed $K>0$, there are
weights $|B_j|=1$, with $w=1$ for $k\ge2$ and $w$ the
indicator of a fixed class for $k=1$,
for which the modulus of \eqref{eq:harmonic} is bounded away
from zero. The weights can be chosen for each $X$ and its
thresholds so as to work for every $U$ with $X/U\to\infty$.
\end{thm}

In particular, without the external twist only a Dirichlet
character at height zero can survive this averaging. The
condition on the length in logarithmic coordinates is essential.
Already for a single factor $n^{it_0}$ with $t_0\ne0$ and
$w=B_1=1$, a window $X/U=e^a$ with $e^{iat_0}\ne1$ gives a
nonvanishing modulus at $\tau=0$.

Here is the exact limitation at one site. For an expression
$A(B)$ of the form \eqref{eq:corr} or \eqref{eq:harmonic}
with $k=1$, let $\mathcal B$ be the mean of $B(R_y(L_1(n)))$
for $n$ uniform on $[X,2X]$ or with law $1/(nH)$ on $(U,X]$,
respectively. In the latter mean use zero on omitted terms.

\begin{prop}[One site]\label{prop:one}
For fixed $g_1$ and $y\to\infty$, uniformly over the
periodic weights of fixed period, the ordinary intervals and
the disk-valued $B$, we have
\[
              A(B)=A(1)\mathcal B+o(1),\qquad
              \sup_{|B|\le1}|A(B)|=|A(1)|+o(1).
\]
In the harmonic case assume $X/U\to\infty$ and $\tau$ fixed.
\end{prop}

For example, take $L_1(n)=n$ and the multiplicative function
equal to one on odd integers and minus one on even integers.
It satisfies both conditions of Theorem~\ref{thm:converse},
but with $w=1$ its ordinary mean tends to zero even after
optimal weighting.

\subsection{Prediction up to a common translation}

Let $q\ge2$ be fixed. Put $Z_j=\Omega(L_j(n))\bmod q$ with
$n$ uniform on $[X,2X]\cap\Z$, and let each site send a message
$M_j$ depending only on $R_{y_j}(L_j(n))$. The rules can depend
on $X$. The receiver sees all the messages, and may also see
$n\bmod m$ for fixed $m$. Message alphabets have bounded cardinality
as $X\to\infty$. Write $\mathbf 1=(1,\ldots,1)$.

\begin{thm}[A missing translation]\label{thm:colours}
For any divergent thresholds, the joint law of the received
data and $Z=(Z_1,\ldots,Z_k)$ changes by $o(1)$ in total variation
when $Z$ is replaced by $Z+a\mathbf 1$, for any $a\in\Z/q\Z$.
The success probability of any decoder is at most
\begin{equation}\label{eq:bounds}
 \frac1q+o(1) \quad\text{for }Z,\qquad
 \frac{\gcd(q,\sum_j c_j)}q+o(1)
         \quad\text{for }\sum_j c_j Z_j\bmod q ,
\end{equation}
where the $c_j$ are any fixed integers. If in addition
\begin{equation}\label{eq:low}
        \limsup_{X\to\infty}\max_j\frac{\log y_j}{\log\log X}\le1,
\end{equation}
there are messages, with just $q$ values at each site, from which
one recovers \emph{all} the differences $Z_j-Z_1$ with probability
$1-o(1)$. These same messages attain both bounds in
\eqref{eq:bounds} up to $o(1)$, without the residue.

The same assertions hold when $n$ has probability $1/(nH)$
on $(U,X]$, where $X/U\to\infty$. One choice of the messages
in the construction works for both laws and all such $U$.
For any omitted initial arguments define $Z$ and the messages
arbitrarily.
\end{thm}

At $q=2$ this gives the assertions about Liouville signs.
The impossibility result only concerns bounded alphabets.
The full cofactors can carry much more information
when examined jointly. The constructive part rests on the
approximation
\[
 \exp(2\pi i Z_j/q)\,B_j(R_{y_j}(L_j(n)))\ \simeq\ n^{it}
\]
with the \emph{same} $t$ at all sites. We arrange the approximation
in mean square up to fixed rotations at the sites. A single
partition of the circle then gives the messages. The source of
this high frequency is simultaneous resonance at small primes.

\subsection{Relation to earlier results}

Tao and Ter\"av\"ainen \cite[Theorem 1.2 and Corollary 1.6]{TTlog}
identified an obstruction on the product in logarithmically
averaged Elliott correlations. In their work on ordinary averages
\cite[Theorem 1.7, Corollary 1.8 and Remark 1.9]{TT} they obtained
cancellation at almost all scales when the product does not even
weakly pretend to a twisted character. Weak pretence there asks
for the partial sums in \eqref{eq:pret} to be $o(\log\log x)$
up to $x$. In the cancellation assertion for ordinary averages
we remove the exceptional scales, require only divergence of
the distance, and allow the separate weights. Our assertion
concerns vanishing. The structural descriptions of remaining
correlations in those papers address a further question.
For logarithmic averages the absence of a real twist at
$\tau=0$ is already a feature of \cite{TTlog}. Here the
obstruction again involves finite distance and applies to
separate weights with arbitrarily slow thresholds.

For example, let $f$ be completely multiplicative with
\[
        f(p)=\exp\big(i/\sqrt{\log\log p}\big)\quad(p\ge3),
                    \qquad f(2)=1 .
\]
For any fixed nonzero integer $a$, the distance squared from
$f^a$ to one up to $x$ is asymptotic to
$\tfrac12a^2\log\log\log x$ by Mertens' theorem and partial
summation. Thus $f^a$ weakly pretends to one. It cannot satisfy
\eqref{eq:pret}. Indeed for nonprincipal $\chi$ or for $t_0\ne0$,
the prime number theorem in fixed progressions with its classical
error term gives $\sum_{p\le x}\chi(p)p^{-1+it_0}=O_{\chi,t_0}(1)$
by partial summation. Replacing the numerator by
$\chi(p)p^{it_0}\overline{f(p)^a}$ in the harmonic sum costs
$o(\log\log x)$ since $f(p)\to1$. A principal character at
height zero changes only finitely many terms of the distance
from one. Consequently Theorem~\ref{thm:main} treats arbitrary
fixed powers of $f$ on the forms whenever the sum of the
exponents is nonzero.

Criteria involving an individual factor have a different scope.
For instance Klurman, Mangerel and Ter\"av\"ainen
\cite[Theorems 1.2 and 1.7]{KMT} studied hypotheses on factors
and their powers at almost all scales. For two sites the ordinary
corrected Elliott theorem of OpenAI \cite[Theorem 1.2 and
Corollary 1.3]{OAI7} uses uniform nonpretentiousness of one factor.
For quantitative binary results see \cite[Theorem 1.1]{Anon}
and \cite[Theorem 1.1]{ZL}.
The proposed higher order argument of \cite{E} under Dirichlet GRH
gives restrictions on \emph{each} factor and on their simultaneous
frequencies. Its treatment of separate cofactor weights permits
one arbitrarily slow threshold, with the others at least
$\exp((\log X)^\alpha)$ for fixed $\alpha>0$. The present criterion
allows all thresholds to be arbitrarily slow. It is silent on
cancellation for an even number of unweighted Liouville functions.

The proof starts from Vojdanovski's recovery of an exterior
conditional mean on prime progressions \cite[Part I]{V}. We use
the method of proof of that result, with complex letters as in
\cite[Section 11]{E}, and enlarge the prime band. Neither the
local uniformity theorem of \cite{V} nor the conditional analytic
estimate of \cite{E} enters the argument. In particular, when
specialized to odd products of unweighted Liouville signs, the
proof uses the recovery part alone of the work on ordinary
Chowla correlations. For earlier results on odd products see
\cite{TTodd,TT}. The prediction problem also differs from the
study of the joint signs in prescribed prime-factor windows
in \cite{Pouly}. Here the whole cofactor is available to a
separate test at each site.

\subsection{Why use two steps with a common prime?}

Here is the form of the necessary condition that we will prove.
Let $X$ run through a sequence tending to infinity. Suppose
$f_{j,X}\colon\N\to\D$ satisfy, for every fixed prime $p$, for
all sufficiently large $X$ and all $n\ge1$,
\begin{equation}\label{eq:rule}
 f_{j,X}(pn)=\phi_{j,X}(p) f_{j,X}(n),\qquad
 \phi_{j,X}(p)\in\T,\qquad \phi_{j,X}(p)\to\phi_j(p).
\end{equation}
Extend all phases completely multiplicatively and set
$\Phi=\prod_j\phi_j$. There is no requirement at a prime growing
with $X$.

\begin{prop}[Dilation criterion]\label{prop:main}
If \eqref{eq:rule} holds and for some fixed $C,m$
\begin{equation}\label{eq:large}
 \limsup_{X\to\infty}\sup_{I,w}
 \frac1X\left|\sum_{n\in I\cap\Z} w(n)
                 \prod_j f_{j,X}(L_j(n))\right|>0 ,
\end{equation}
then $\Phi$ satisfies \eqref{eq:pret}.
\end{prop}

To see the issue, consider a nonzero limiting correlation $c$.
A dilation by a prime $p$ changes the expected value to
$\Phi(p)c$ and imposes a divisibility condition on the starting
point. A common prediction of the letters makes it possible to
remove that condition. But $\Phi(p)$ could itself oscillate
arbitrarily on the primes. We use the same $p$ in two independent
samples, with steps $rp$ and $sp$. The resulting product is
\[
               \Phi(rp)c\,\overline{\Phi(sp)c}
                        =|c|^2\Phi(r)\overline{\Phi(s)} .
\]
We can now replace the primes by a fixed sieve. The remaining
divisibilities by $r$ and $s$ still have to be handled.

Two features of this problem determine the proof. First, after
approximating the readings by nilsequences, only finitely many
ratios $s/r$ can retain a prescribed amount of dependence between
the two irrational parts. Indeed a horizontal obstruction at
degree $j>0$ sees a combination $r^j\alpha+s^j\beta$. Two distinct
ratios would determine both coefficients. Second, in a term with
an error at one site, the congruence $r\mid z+v$ is also the
congruence $r\mid z+v+h_jrp$. This bounds the average cost of
that error by one second moment of divisor counts, regardless
of the number of sites.

We give the arithmetic consequence of this second moment first
in Section~\ref{sec:divisors}. Sections~\ref{sec:recovery}
and~\ref{sec:common} produce the two averages. Sections~\ref{sec:orbits}
and~\ref{sec:comparison} compare them, completing the proof of
Proposition~\ref{prop:main} and Theorem~\ref{thm:main}.
Section~\ref{sec:construction} proves the converse.
In Section~\ref{sec:windows} we fix the height in logarithmic
averages and give the matching construction.
Sections~\ref{sec:single} and~\ref{sec:colours}
treat one site and prediction, respectively. All uses of the letter $X$ as a cutoff are separate
from the large internal scales chosen after taking a limit law.

\section{Testing the product on distributions of divisors}
\label{sec:divisors}

We will detect the individual prime defects in \eqref{eq:pret}
by comparing dilations whose ratios are close in two senses.
An ordinary real ratio records the scale. Its reduction modulo
each fixed integer records the progressions. We allow
distributions on the dilations since a single divisibility
constraint can be very costly.

Give $\widehat{\Z}$ its Haar probability measure $dz$ and put
$K_d(z)=d\ind_{d\mid z}$ for a positive integer $d$. For a finitely
supported probability $\mu$ on $\N$ let
\begin{equation}\label{eq:gcd}
 \Gr(\mu)=\sum_{a,b}\mu(a)\mu(b)\gcd(a,b)
          =\int_{\bZ}\left(\sum_d\mu(d)K_d(z)\right)^2 dz .
\end{equation}
The equality follows from $\int K_a K_b\,dz=ab/\operatorname{lcm}(a,b)$.
For example, $\Gr$ of the uniform law on primes in $[Y,2Y]$ has
order $\log Y$. If we use probabilities $1/(Vp)$ on a finite set
of primes of reciprocal mass $V$, we have
\begin{equation}\label{eq:gcdprimes}
 \Gr(\mu)=1+\sum_p(p-1)\mu(p)^2\le 1+1/V .
\end{equation}
We can keep this cost bounded with primes as large as we please.

\begin{defn}\label{def:admissible}
Put $\cU=\unit$ and $J=(1/2,2)$. For $(x,u)\in J\times\cU$
call a sequence of finitely supported laws of pairs $(r,s)$
\emph{admissible at $(x,u)$} if the following hold.
\begin{enumerate}
\item On the supports, $r,s$ are distinct positive integers,
$s/r\in J$ and the least prime factor of $rs$ tends uniformly
to infinity.
\item For each of the two marginal laws, $\Gr$ remains bounded
along the sequence.
\item Uniformly on the supports $s/r\to x$ and, for each fixed
$q$, eventually $sr^{-1}\equiv u\bmod q$.
\end{enumerate}
\end{defn}
The last congruence makes sense for all sufficiently late pairs.
In particular, we interpret convergence in the residue variable
one modulus at a time. A fixed finite set of rational ratios is
eventually avoided. A reduced ratio other than one would require
a fixed prime factor and the ratio one has been excluded.

\begin{prop}\label{prop:arithmetic}
Let $\Phi$ be a completely multiplicative phase. Suppose that for
each $(x,u)\in J\times\cU$ and each two sequences admissible there,
with independent draws $(r,s)$ and $(r',s')$, one has
\begin{equation}\label{eq:property}
 \E\left|\Phi(s)\overline{\Phi(r)}
           -\Phi(s')\overline{\Phi(r')}\right|\longrightarrow0 .
\end{equation}
Then $\Phi$ satisfies \eqref{eq:pret}.
\end{prop}

We first obtain a character from the comparison of primes.
We will still have to show that the squared distance to the
character is summable. That part uses composite integers.

\subsection{Prescribing real and residue ratios}

\begin{lem}\label{lem:prescribe}
Fix any finite list $(x_i,u_i)\in(0,\infty)\times\cU$, $1\le i\le h$.
There exist finite probability laws on tuples of distinct primes
$P,P_1,\ldots,P_h$ with all the primes tending to infinity,
$\Gr\le2$ for each marginal, and
\[
 P_i/P\longrightarrow x_i,\qquad P_iP^{-1}\longrightarrow u_i
                    \quad\text{modulo each fixed integer}
\]
uniformly on the supports.
\end{lem}
\begin{proof}
At stage $j$ take $q=j!$ and fixed open intervals in
$(0,\infty)$ centered at the $x_i$ of radii at most $1/j$,
with closures in $(0,\infty)$. Choose $P$ with probabilities
$1/(VP)$ on an interval of primes of reciprocal mass $V$,
starting beyond $j$ and sufficiently far out as specified below.
Given $P$, choose the $P_i$ successively and uniformly in
$P$ times the corresponding intervals, in the classes
$u_iP\bmod q$, excluding all primes already chosen.
By the prime number theorem in fixed progressions there are
at least $c_jP/\log P$ possibilities at each choice, for all
$P$ large enough. The starting point may also be taken large
enough that all choices exceed $j$.

A particular prime $\ell$ can occur as $P_i$ only from
$P\in[c'_j\ell,C'_j\ell]$. There are $O_j(\ell/\log\ell)$ such
bases, each of probability $O_j(1/(V\ell))$ and with conditional
probability $O_j((\log\ell)/\ell)$ of producing $\ell$. Hence
$\Pr(P_i=\ell)\le C''_j/(V\ell)$. Now take the upper end of the
interval for $P$ large enough that $V$ exceeds one and all the
constants $C''_j$. The identity in \eqref{eq:gcdprimes} gives
the result for every marginal. Only the prime number theorem
with fixed modulus was needed at each stage.
\end{proof}

By the lemma, admissible sequences exist at each $(x,u)$.
Under \eqref{eq:property}, $\Phi(s)\overline{\Phi(r)}$ converges
in mean absolute value to a common constant $b(x,u)\in\T$ along
all these sequences. Indeed, comparison of any two subsequences
shows that the expectations are Cauchy. Two independent copies
and Jensen's inequality then give convergence to the limit of
the expectations in mean absolute value. Unit modulus passes
to this limit.

The function $b$ is continuous. For any convergent sequence of
parameters in $J\times\cU$, take at the $j$th parameter a single
law from Lemma~\ref{lem:prescribe} whose expectation is within
$1/j$ of $b$ at that parameter. Take the primes larger than $j$,
the errors of the real ratios smaller than $1/j$ and the
congruences correct modulo $j!$. This diagonal sequence is
admissible at the limiting parameter, since the marginal costs
are at most two. This proves continuity. With two ratios
$(x,u),(xy,uv)$ from the same base, the three prime pairs give
\[
 b(x,u)b(y,v)=b(xy,uv)\qquad(x,y,xy\in J).
\]
For $x=1$ this gives a continuous character of $\cU$. Its kernel
is open since a sufficiently short arc about one contains no
nontrivial subgroup of $\T$. Indeed an open subgroup of $\cU$
maps into that arc by continuity. The character therefore factors
through a finite group of units, giving a Dirichlet character
$\chi$. For $u=1$ the logarithm of $x$ and a continuous choice
of argument near one give the local additive Cauchy equation.
Continuity gives a linear function there and subdivision extends
the formula throughout $J$. Hence for some real $t_0$,
\begin{equation}\label{eq:ratiochar}
                         b(x,u)=x^{it_0}\chi(u).
\end{equation}
Let $\widetilde\chi$ be the completely multiplicative phase agreeing
with $\chi$ at primes outside its modulus and equal to one at the
remaining primes. The phase $g(n)=\Phi(n)\overline{\widetilde\chi(n)}
n^{-it_0}$ has the following property on every admissible sequence,
\begin{equation}\label{eq:removed}
                         \E|g(s)-g(r)|\to0 .
\end{equation}

\subsection{Multiplying by an auxiliary prime}

We want to test $g(d)$ for a large integer $d$. The pair $(1,d)$
need not have comparable entries. The idea is to compare $dP$
with a prime $S$ close to $dP$, after first arranging that
$g(S)$ is close to $g(P)$. The latter task can use many successive
ratios because $d$ will be fixed during that construction.

\begin{lem}\label{lem:auxprime}
Suppose \eqref{eq:removed} holds. Let $\mu_j$ be finite probability
laws on integers $d$ all of whose prime factors exceed $j$, with
$\sup_j\Gr(\mu_j)<\infty$. We allow $d=1$. Then
\begin{equation}\label{eq:averageone}
                       \E_{\mu_j}|g(d)-1|\longrightarrow0.
\end{equation}
\end{lem}
\begin{proof}
Fix $j$ and an individual $d$ in the support. Choose $h$ with
$d^{1/h}<2$ and apply Lemma~\ref{lem:prescribe} with ratios
$d^{1/h},\ldots,d^{(h-1)/h},d$ to a base prime $P$.
The last unit is any lift to $\cU$ of $d\bmod j!$, which exists
by the support assumption. The other units can be one.
Write $S=P_h$. In this construction, still with $d,j$ fixed,
each consecutive pair starting with $P,P_1$ follows an admissible
sequence. By \eqref{eq:removed} and the triangle inequality one
can choose a finite conditional law given $d$ such that
\[
 \E(|g(S)-g(P)|\mid d)<1/j,\qquad
 |S/(dP)-1|<1/j,\qquad S\equiv dP\bmod j!.
\]
This works also for $d=1$ with $h=1$. Both prime marginal costs
are at most two. We take all primes larger than $j$ and than the
largest element of the support of $\mu_j$.

Draw $d$ according to $\mu_j$ and then use this law. For two
independent draws,
\[
                  \gcd(dP,d'P')=\gcd(d,d')\gcd(P,P').
\]
Conditionally on $d,d'$, the expected last gcd is at most two
by Cauchy--Schwarz in \eqref{eq:gcd}. Thus the marginal cost of
$dP$ is at most $2\Gr(\mu_j)$ and that of $S$ is at most two.
Now $(dP,S)$ is admissible at $(1,1)$ after discarding finitely
many terms. Its entries are distinct even when $d=1$. Apply
\eqref{eq:removed} to obtain $\E|g(dP)-g(S)|\to0$. The other
comparison with $g(P)$ and complete multiplicativity prove
\eqref{eq:averageone}.
\end{proof}

\subsection{Small prime defects}

\begin{proof}[Conclusion of the proof of Proposition~\ref{prop:arithmetic}]
Write $g(p)=\exp(i\theta_p)$, $-\pi<\theta_p\le\pi$. If for some
$\eps>0$ the primes with $|\theta_p|\ge\eps$ have divergent
reciprocal sum, take probabilities proportional to $1/p$ on
finite subsets above $j$ of reciprocal mass at least one.
Their costs are at most two by \eqref{eq:gcdprimes},
contradicting Lemma~\ref{lem:auxprime}.

Suppose still that $\sum_p\theta_p^2/p=\infty$. One sign gives
a divergent sum. Conjugating if necessary, at stage $j$ take
a finite set $\cP_j$ with
\[
 p>j,\qquad 0<\theta_p<1/j,\qquad
                 1\le\sum_{p\in\cP_j}\frac{\theta_p^2}p\le1+o(1).
\]
The restriction on the size of the angles costs a finite sum
for each $j$, and we stop at the first crossing of one.
Form $d$ by including each prime in $\cP_j$ independently with
probability $\theta_p/p$, to exponent one. The cost and the
phase have different leading terms. For the law $\mu_j$ of $d$,
\begin{align*}
 \Gr(\mu_j)&=\prod_{p\in\cP_j}
       \left(1+(p-1)\frac{\theta_p^2}{p^2}\right)\le\exp(1+o(1)),\\
 \E g(d)&=\prod_{p\in\cP_j}
       \left(1+\frac{\theta_p}p(\exp(i\theta_p)-1)\right)
                         =\exp(i+o(1)).
\end{align*}
In the first line the prime must occur in both independent draws.
In the second line the sum of the cubic errors is $O(1/j)$ and
the sum of the squared increments is $o(1)$. The second line
contradicts \eqref{eq:averageone}. Thus $\sum_p\theta_p^2/p$
is finite. This proves \eqref{eq:pret}, since the primes of
the modulus contribute only a finite sum.
\end{proof}

We have reduced Proposition~\ref{prop:main} to the comparison
\eqref{eq:property}. Its hypotheses allow $r,s$ to be composite
and to have common factors. All costs will be paid by the
two marginal quantities in \eqref{eq:gcd}.

\section{One observation for several prime intervals}
\label{sec:recovery}

We start from \eqref{eq:rule} and \eqref{eq:large}. Our aim
in this section is to replace each reading by a single short
description valid for many different dilations. The price of
this replacement may depend on the ratio of the largest prime
to the smallest. We will take that ratio to infinity only after
the replacement has been made.

\subsection{Limit laws on a positive time axis}

Let $A$ be a common multiple of the slopes. By \eqref{eq:rule}
we may multiply the $j$th argument by $A/a_j$ at the expense
of a constant phase. With the substitution $n'=An$, we have
integer shifts $A b_j/a_j$ and a periodic restriction on $n'$.
The shifts are distinct. By a fixed translation, take them to
be $h_1,\ldots,h_k$ with $h_1=0$. Finite initial segments and
bounded endpoint changes cost $o(1)$. We keep $m$ for the new
period.

The following construction is the vector version of
\cite[Section 2]{V} and \cite[Section 11]{E}. For positive reduced
rationals put $f_{j,X}(a/b)=f_{j,X}(a)\overline{\phi_{j,X}(b)}$,
and use zero at nonpositive rationals. For every fixed positive
integer $d$ and all sufficiently large $X$,
\[
                  f_{j,X}(du)=\phi_{j,X}(d)f_{j,X}(u)
                      \qquad(u\in\Q).
\]
Indeed cancel the gcd of $d$ and the denominator, and apply
\eqref{eq:rule} at the divisors of $d$. No rule at the prime
factors of the denominator is required.

Pass to a subsequence exhibiting \eqref{eq:large} and take a
vague limit on $(0,\infty)\times\bZ\times(\D^k)^\Q$,
\[
 \cM=\lim\sum_{n\ge1}\frac1n\,
   \delta_{(n/X,\,n,\,(f_{j,X}(n+i))_{j,i})}.
\]
The last two spaces are compact metrizable and the mass on compact
time intervals is bounded. The base $(t,z)$ has measure $(dt/t)\,dz$
by summation on fixed residue classes. Write $X_{j,i}$ for the
coordinates of the vector $X_i$ in a sample $y$ and put
\[
 Sy=(t,z+1,(X_{j,i+1})_{j,i}),\qquad
 D_dy=(dt,dz,(\phi_j(d)X_{j,i/d})_{j,i}).
\]
In the latter formula $dt,dz$ denote multiplication by $d$.
Then
\begin{equation}\label{eq:law}
 S_*\cM=\cM,\qquad (D_d)_*\cM=K_d\cM,\qquad
 D_dS=S^dD_d,\qquad D_dD_e=D_{de}.
\end{equation}
The first two identities follow by a shift of the summation
variable and the substitution $n'=dn$, using the rational rule
on each cylinder. The map $D_d$ is an isomorphism onto the slice
$d\mid z$. For $I=[a,b]\subset(0,\infty)$ with $a<b$, write
$\mu_I$ for the restriction to this time interval normalized
by $\log(b/a)$.

Put
\[
 M_{j,i}=\E[X_{j,i}\mid t,z,(X_l)_{l\ne i}].
\]
We leave out the entire vector at $i$. One can first make
$\cM$ a probability by changing the time marginal to $e^{-t}dt$,
since the conditioning includes time. The bijections on exterior
indices and the slice identity give
\begin{equation}\label{eq:equiv}
 M_{j,i}\circ S^v=M_{j,i+v},\qquad
 M_{j,di}\circ D_d=\phi_j(d) M_{j,i}.
\end{equation}

\begin{lem}\label{lem:ext}
Each $M_{j,i}$ is measurable from the base and the letters
outside any prescribed finite set of rational indices.
In an integral against a bounded function of the base of compact
time support, a product of letters at distinct indices can be
replaced by the product of the corresponding $M_{j,i}$.
\end{lem}
\begin{proof}
Use the divisor exchange of \cite[Lemma 3]{V} as in
\cite[Lemma 11.1]{E}. Fix $I=[a,b]$ and approximate $M_{j,0}$
with squared integral error below $\eps$ on $[a/2,2b]$ by a
disk-valued $f$ of the base and $X_l$ for $l$ in a finite
$L\subset\Q\setminus\{0\}$. For large $Q$ take the family
$\cD\subset[Q,2Q)$ of \cite[Section 3.1]{V}, with
$\mu=\sum_{d\in\cD}1/d$ and $W(z)=\sum_{d\in\cD}\ind_{d\mid z}$.
The property we need from \cite[Lemma 8]{V} is that $W$ tends
to infinity in probability under the density $W/\mu$ on Haar
residues.

Draw $d$ with probabilities $1/(d\mu)$ and $y$ with law
$\mu_{[Qa/d,2Qb/d]}$. By \eqref{eq:law}, $x=D_dy$ has
density $W(z(x))/\mu$ against $\mu_{[Qa,2Qb]}$. Given $x$,
the conditional law of $d$ is uniform over its $W(z(x))$ choices.
Draw $e$ independently from this conditional law. By exchangeability
and \eqref{eq:equiv},
\[
 \E\abs{\overline{\phi_j(d)}\phi_j(e) f(D_e^{-1}D_d y)
                        -M_{j,0}(y)}^2
                   \le\eps/\log(2b/a).
\]
The letters used have indices $el/d$, $l\in L$.
Set the predictor to zero on a collision with the excluded
finite set $E_0$. Given $x,d$, the probability of a collision
is at most $\min(1,|E_0||L|/W(z(x)))$, of mean $o(1)$.
Average over $e$ at fixed $y,d$. The weights use only the base.
All the lower time intervals contain $I$ and have the same
logarithmic length. Jensen's inequality, restriction to $I$ and
averaging in $d$ give an approximation of squared integral error
$\le\eps+o(1)$ from the allowed field. This proves the first
claim for $i=0$. For general $i$, take $a_0$ clearing its
denominator and use
$M_{j,i}=\overline{\phi_j(a_0)}M_{j,0}\circ S^{a_0 i}D_{a_0}$
with excluded set $a_0(E_0-i)$. In a product one may therefore
condition at each index in turn, even after replacing earlier
factors by their conditional means.
\end{proof}

After a constant change of time unit we obtain a continuous $a$
supported on $[2,5/2]$ and a function $\psi$ modulo $m$, both
bounded by one, such that
\begin{equation}\label{eq:c}
       c=\int a(t)\psi(z)\prod_j M_{j,h_j}\,d\cM\ne0.
\end{equation}
Indeed take limits of the normalized endpoints and the finitely
many values of the periodic weight. An initial segment of relative
length $\eps$ costs at most $\eps+o(1)$, and the positive endpoints
have zero mass. On compact time intervals multiplication by $t$
converts harmonic to ordinary normalization. Approximate by
continuous functions and partition into finitely many pieces
supported on dilates of $[2,5/2]$. Some piece has nonzero integral.
The identities \eqref{eq:law} persist under rescaling, and
Lemma~\ref{lem:ext} gives \eqref{eq:c}.

\subsection{Recovery with a common band}

Write $[H]=\{0,\ldots,H-1\}$ for an integer $H\ge1$.
An observation is a measurable function on the law. We say
that its sliding words of length $H$ lie in a dictionary if
$(C(S^v y))_{v\in[H]}$ lies in that deterministic finite set
for almost every $y$.

\begin{lem}[Common recovery]\label{lem:recovery}
For each fixed integer $D\ge2$ there are arbitrarily large
powers of two $P$ and disk-valued observations $C_{j,P}$ such
that along this sequence
\begin{equation}\label{eq:recover}
 \E_{\substack{P\le p<2DP\\p\ {\rm prime}}}
 \sum_j\int_{1/D\le t\le5}
       |C_{j,P}(D_p y)-\phi_j(p)M_{j,0}(y)|^2\,d\cM(y)=o_D(1).
\end{equation}
For each $j$ the sliding words of length $P$ lie in a dictionary
of logarithmic cardinality $o_D(P/\log P)$.
The observations are the same throughout the displayed band.
\end{lem}

\begin{proof}
Write V for the GitHub PDF of \cite{V}. We use the proof of
V, Proposition 4, in its Sections 3--7. The changes to disk
observations at a single site were made in \cite[Lemma 11.2]{E}.
Here the predictors may read vectors, the band has a larger
fixed ratio, and all components must use the same $P$.
We verify the changes at the points where these issues enter.
The arithmetic estimates on the divisor sets, bins and costs
are those of V. In the rest of this proof we use the stage
notation of V, writing $k_0$ for its number of slots per stage
and $j$ for a component.

\subsect{The initial dictionary}
For a prescribed precision, approximate all $M_{j,0}$ in V, (20)
by functions $f_j$ of a finite time partition into intervals,
a fixed residue and finitely many exterior vectors. On each
base cell take the functions continuous in the vectors.
These functions are dense by compact approximation, followed
by projection to the disk. Refine the cells and use the union
$L$ of all the queried indices, adding a dummy exterior index
if necessary. Thus the common denominator, the family of
divisors, the weight and the cap in V, Theorem 7, are the same.

For $d\mid z+i$, replace the prediction of V, Section 3.2, by
$\phi_j(d) f_j(D_d^{-1}S^i y)$. It reads the vectors at
$i+dl$, $l\in L$, with the rotation
$\overline{\phi_{j'}(d)}$ in component $j'$. Quantize the sampled
vectors in a fixed finite net before rotation. The rotations
are isometries, so uniform continuity gives an arbitrarily
small uniform error at the chosen precision. In the sampling
of V, Proposition 9, the masks of two terms at $i$ are independent
unless $dl=d'l'$ for some $l,l'\in L$. With $\theta$ the sampling
probability, $h=|L|$ and $U$ the lower bound for the divisor
count, the variance in squared modulus is at most
$h^2/(U\theta^h)$ by counting these coincidences. Project onto
the disk. This cannot increase the distance to the target.
The variance here is about the average with quantized inputs.
It is this average that we compare to the unquantized one,
so the continuity error carries no inverse sampling probability.
The net costs a fixed logarithmic amount per retained vector.
The same counting and choice of mask as in V give (15) there,
decreasing its positive constant if needed. Separate masks
are allowed for each output. V, (14), controls
the total weight of the continuity error. Equation \eqref{eq:equiv}
gives the approximation in V, (16). Taking the least of finitely
many positive constants at each precision gives a common
diagonal choice of $Q$ in V, (23)--(25).

\subsect{Iteration}
In V, Lemma 10, the entropy minimization (22) is unchanged.
For a disk-valued variable the expectations under two laws
differ in modulus by at most twice their total variation
distance. Hence Pinsker's inequality gives the same upper
bound $2I_b(A_d;A_{d'}\mid\mathcal G_\Gamma)$ for the expected
squared change of a conditional mean. In the squared norm of
a sum use a conjugate on the second factor. The diagonal
estimate $4\beta$ and the off-diagonal Cauchy--Schwarz estimate
$2\sqrt{2J}$ in the proof of (21) remain valid. In particular
the old root mean square error has coefficient one.

In V, Section 5, use time intervals at stage $i$ given by
\[
 I_i=[\exp(ik_0\Delta)/(1000D^2),\,10000D].
\]
The inclusion in (35) and the bound $1+O(k_0\Delta)$ for the
ratio of logarithmic lengths still hold. At a row of step $d$
read the preceding word after rotation by $\phi_j(d)$.
The target has this same rotation by \eqref{eq:equiv}. Thus
(36) is unchanged. The input word is fixed before the choice
of the new bins. The squared error is at most four, so that
the averaging in (37) uses only independence of the two sets
of primes in the weights. Neither the message counts nor the
incidence weights change. The induction of V, Theorem 12,
therefore gives (32)--(38) for every component, with the same
bins and with separate choices of the retained messages.

At the two stages in V, Corollary 13, keep (39) and use in
(40) the lower and upper intervals, respectively,
\[
            J^+=[1/(4D^2),128D],\qquad J_0=[1/D,32D].
\]
They fit the enlarged intervals above, including the upper
rescaling by the dyadic rounding of the suffix product.
The ratios of logarithmic lengths are bounded for fixed $D$.

\subsect{Fitting composite and prime rows}
Keep the prefix $b$, suffix $b'$ and upper block length $N_b=PH_b$
of V, Section 6. The product $d$ in a composite row still
satisfies $P\le d\le3P$. Take the lower interval $I=[1/D,16]$
and use $J_0,J^+$ as above. The only prime list being enlarged
is the top list $\cP=[P,2DP)\cap\{\text{primes}\}$. Write
$M=|\cP|\asymp_D P/\log P$ and $\nu=\E_{p\in\cP} K_p$.
For a step $e=d$ or $e=p$ there are at most $H_b$ entries,
\[
  e/N_b\ll_D 1/H_b,\qquad (P/e)J_0\subset J^+,\qquad
                        (p/P)I\subset J_0.
\]
In (48) a given top prime now belongs to $O_D(1)$ possible
lists indexed by dyadic $P$. Its unconditional atom after
averaging the suffix bins is still $O_D(1/(pV_\ell))$ by
the estimate on the last bin there. The gcd identity
\eqref{eq:gcd} gives second moment $1+O_D(1/V_\ell)$.
The other two averages in (48) do not involve this new list.
These facts give (49)--(50), with constants allowed to depend
on $D$, by extending the input errors to all $H_b$ entries
and the full lower interval.

For each step $e$ the dictionary to be fitted is
$\phi_j(e)\mathcal W_b$, with $\mathcal W_b$ the lower
dictionary of this component. Pairwise squared distances of
words at the same row are unchanged under this rotation.
They lie in $[0,4]$. In the concentration comparisons (51)--(53)
the earlier weights and their independence are unchanged. The
terms with a top prime use that a distinct top prime hits a
row at most once, since it is coprime to its step and exceeds
$H_b$. Each such term is bounded by $O_D(BR_*/H_b)$ in the
notation of V, (53), and the variance sum by
$O_D(BR_*L_e(W)/H_b)$. The terms in (51)--(52) use the same
bounds there up to a factor depending on $D$ from $e/N_b$.
Thus Bernstein's inequality and the same word counts give
all three comparisons. Fit a composite word to the upper
message and a prime word to the fitted composite entries at
intersections, as in V, Section 6.4. All comparisons are in
upper coordinates, with the same target $M_{j,v}$ even at
an intersection of differently rotated rows. The minimizations
and the triangle inequality therefore yield (54)--(55).
Sum the nonnegative errors of (55) over the components before
choosing a single suffix by averaging. This is where the
common $P$ is fixed.

\subsect{Removing dependence on the sampled prime}
The alignment modulo $PH_b$ in V, Section 6.5, can now be
chosen separately for each component. This modulus is coprime
to every top prime since $P$ is a power of two and $p>H_b$.
For each hypothetical record and a prescribed start modulo
$p$, the reconstruction includes the known rotation $\phi_j(p)$
and does not use the actual top residues. The unweighted row
mass is at most $1+2D/H_b$. In the event estimate for
$L_p(\nu^{(-p)})$ the other top primes contribute independent
terms bounded by $O_D(R_*/H_b)$, with total mean at most
$1+2D/H_b$. The exceptional probability is therefore at most
$O_D(M\exp(-c_D H_b/R_*))$. The count of incident edges on
the good set gives the same Lipschitz bound $O(B/M)$ for
the comparison of pairs. The logarithmic record count $L_0$
in (46) is unchanged. Consequently the bounded differences
estimate after extension and the union bound cost
\[
                  O_D\big(B\sqrt{(1+L_0)/M}\big)=o_D(1)
\]
by (44)--(46). The variance identity for unmarked pairs is
valid in the disk. Reinstating one mark uses the bound
$4B(1+2D/H_b)$ for the summands in Hoeffding's inequality,
again with the same record count. This gives (45) with
$|C_b(D_p x)-\phi_j(p)M_{j,0}(x)|^2$ and the interval $I$.
Here $C_b$ denotes the upper observation for the component
being considered.

\subsect{Removing prefix weights}
Use the prefix divisor $d$, auxiliary weights $U_{b,\mathbf r}$
and their average $R$ of V, Section 7. Since $T_b\le d\le3T_b$,
restrict to $[d/D,5d]\subset T_b I$ before substituting $D_d$.
The comparison in (56) becomes
\[
 \E_{p,b,d_0,\mathbf r}\int_{1/D\le t\le5}
 U_{b,\mathbf r}(z)\,
 |\overline{\phi_j(d)} C_b(D_dD_p y)-\phi_j(p)M_{j,0}(y)|^2
                            \,d\cM(y)=o_D(1).
\]
The lost mass in the initial divisor prior costs at most four
times that mass times a fixed logarithmic length. Use
\[
 C_{j,P}(y)=
 \frac{\E_{b,d_0,\mathbf r}\overline{\phi_j(d)}
             U_{b,\mathbf r}(z(y))C_b(D_dy)}{\max(1,R(z(y)))} .
\]
The auxiliary weights are unchanged by multiplication by $p$.
Jensen's inequality gives \eqref{eq:recover}, with missing
mass bounded by $\log(5D)\int(1-R)_+\,dz=o_D(1)$ from V,
Lemma 11. For each prefix and divisor the reading of a
sliding word uses $D_d S^v=S^{dv}D_d$. Four aligned words and
one offset suffice as on p.~29 of V, since $d\le3H_b$ and the
aligned length is $PH_b$. All rotations are fixed by the prefix
choices, so the count on that page gives $o_D(P/\log P)$
for the logarithmic cardinality. There are only finitely many
components. This proves the lemma.
\end{proof}

\section{Cancelling the phase at a common prime}
\label{sec:common}

Fix the nonzero $c$ of \eqref{eq:c}. For positive integers
$r,s$ with $(rs,m)=1$ and $s/r\in J=(1/2,2)$, we will obtain
a formula for $\Phi(r)\overline{\Phi(s)}$. The pair can have
a large gcd. First $r,s$ are fixed while an internal scale $N$
tends to infinity. Later we will take distributions of such pairs.

\subsection{A comparison on prime steps}

Let $D$ tend to infinity through the factorials, and at stage
$D$ take all the indicated pairs with $r,s\mid D$. Apply
Lemma~\ref{lem:recovery} after dividing the time coordinate by
$D$. Returning to the original time, \eqref{eq:recover} holds
on $[1,5D]$. Write $N=DP$, $Q=N/r$ and take $p\in[Q,2Q)$.
For fixed $D$ these primes form a proportion $\gg_D1$ of the
common list.

For $d=r$ or $s$ and an integer $p$ in this range put
\begin{align}
 A_{d,N}(p)=\int_{N\le t\le10N}
   \E_{v\in[N]} &K_d(z+v)\,a(t/(dp))\,\psi((dp)^{-1}(z+v))
      \notag\\[-2pt]
 &{}\times\prod_j C_{j,P}(S^{v+dp h_j}y)\,d\cM(y).
                                             \label{eq:step}
\end{align}
Here $t,z$ are the coordinates of $y$, and the inverse is taken
modulo $m$. The factor containing $\psi$ is defined to be zero
if the inverse does not exist. Since $d\mid N$,
$|A_{d,N}(p)|\le\log 10$.

\begin{lem}\label{lem:step}
For fixed $D$ and $d=r,s$ we have
\begin{equation}\label{eq:l1}
 \E_{\substack{Q\le p<2Q\\p\ {\rm prime}}}
       |A_{d,N}(p)-\Phi(d)\Phi(p)c|=o_D(1).
\end{equation}
\end{lem}
\begin{proof}
For the sample $x$ in \eqref{eq:c}, the time of $D_d S^{h_j}x$
on the support of $a$ lies in $[1,5D]$ and its density relative
to $\cM$ is bounded by $d$. By \eqref{eq:equiv} and
\eqref{eq:recover}, on average over the primes in question we
may replace
\[
      \phi_j(dp) M_{j,h_j}(x)
                     \quad\text{by}\quad C_{j,P}(D_pD_d S^{h_j}x)
\]
in the integral. The mean absolute error after integration
is $o_D(1)$ by telescoping and Cauchy--Schwarz. Substitute
$y=D_{dp}x$. The upper time lies between $N$ and $10N$
since $N/2\le dp\le4N$. By \eqref{eq:law}, the new density
is $K_d(z)K_p(z)$ since $p>D$ for large $P$. The old residue
is $(dp)^{-1}z$ modulo $m$. Average over a simultaneous
shift $S^v$, $v\in[N]$, using stationarity. The result is
\eqref{eq:step} with an extra $K_p(z+v)$.

We give the deletion argument, following \cite[(8)]{V}.
Allow a deterministic multiplier $\beta(p)\in\D$. At fixed
time the entire array in $p,v$ multiplying $K_p(z+v)$,
including $\beta(p)$, is determined by $z\bmod dm$ and the
words of the observations on an interval of length
$O_{\mathbf h}(N)$. A bounded number, depending on $D,\mathbf h$,
of sliding $P$-words per component suffices. There is thus
a deterministic list of logarithmic size $o_D(P/\log P)$.
For a fixed array $F(p,v)$ on the list, under Haar measure
on $z$ the variables
\[
               \E_{v\in[N]}(K_p(z+v)-1)F(p,v)
\]
are independent and centered as $p$ ranges over the primes.
Their moduli are bounded by $d(2+p/N)$ by counting one
residue class in $[N]$. Hoeffding's inequality on the real
and imaginary parts and a union bound over the list give
expected maximum $o_D(1)$ for the absolute value of their
prime average. Indeed at any fixed positive tolerance the
negative exponent has order at least $P/\log P$. Selection
from the list may depend on the entire sample. This proves
deletion after integration over the bounded logarithmic
time window. Taking $\beta(p)$ to cancel the argument of
the difference of the two integrals, which is deterministic
for each $p$, gives deletion in mean absolute value. This
proves \eqref{eq:l1}.
\end{proof}

Choose $P$ at each $D$ sufficiently far along the sequence
of Lemma~\ref{lem:recovery} for the finitely many errors
in \eqref{eq:l1} to be at most $1/D$, and take $N$ strictly
increasing. For each fixed pair we now have
\begin{equation}\label{eq:jointprime}
 \E_{\substack{Q\le p<2Q\\p\ {\rm prime}}}
     A_{r,N}(p)\overline{A_{s,N}(p)}
           \longrightarrow |c|^2\Phi(r)\overline{\Phi(s)} .
\end{equation}
The step variable is the same in both factors. This is
why \eqref{eq:jointprime} has no unknown phase inside the
prime average.

\subsection{Replacing the prime variable by a fixed sieve}

We recall our convention for Gowers norms. On a finite abelian
group the $2^l$th power of $\|f\|_{U^l}$ is the mean over $x$
and $l$ increments of
$\prod_{\omega\in\{0,1\}^l}\conj^{|\omega|}f(x+\omega\cdot h)$,
where $\conj$ is complex conjugation. On an integer interval
use zero extension in a cyclic group large enough to avoid
wraparound of supported cubes, dividing by the norm of the
interval indicator. The quotient is independent of the group
size once sufficiently large. Indeed the supported cubes lift
to integer cubes by the parallelogram identities. For an
interval of length comparable to the group size the indicator
norm is bounded below by a positive constant.

We shall use the following Cauchy--Schwarz consequence. On a
prime field average a product on linear forms with one
distinguished factor $F$, all other factors bounded by one.
If there are $l$ other forms and each is linearly independent
of the distinguished form, the average is bounded in modulus
by $\|F\|_{U^l}$. In fact for each other form choose a direction
in its kernel increasing the distinguished form by one.
Insert a uniform translation along this direction, remove
the unchanged factor by Cauchy--Schwarz and square the inner
average. In the result the distinguished factor is replaced
by its multiplicative difference with an independent uniform
increment. Retaining earlier increments and repeating removes
one original form at each step, including all its translates.
This proves the bound, with no supremum norm required for $F$.
One may raise the norm order by monotonicity on the group.

Write $\Lambda$ for the von Mangoldt function. For $w$ larger
than the prime factors of $m$ put
\[
 \Lambda_w(p)=\prod_{\substack{\ell<w\\\ell\ {\rm prime}}}
                 (1-1/\ell)^{-1}\ind_{\ell\nmid p}
                          \qquad(p\in\Z).
\]
For every fixed $l\ge2$, Tao and Ter\"av\"ainen
\cite[Theorem 1.4]{TTprime} give
\begin{equation}\label{eq:ttprime}
 \lim_{w\to\infty}\limsup_{Q\to\infty}
       \|\Lambda-\Lambda_w\|_{U^l([1,Q])}=0 .
\end{equation}

\begin{prop}\label{prop:sieved}
There are $\delta_w\to0$ independent of $r,s$ such that for
each fixed pair under consideration,
\begin{equation}\label{eq:sieved}
 \limsup_N\left|
  \E_{Q\le p<2Q}\Lambda_w(p)A_{r,N}(p)\overline{A_{s,N}(p)}
   - |c|^2\Phi(r)\overline{\Phi(s)}\right|\le\delta_w.
\end{equation}
The mean here is over integers and $Q=N/r$.
\end{prop}
\begin{proof}
The prime mean in \eqref{eq:jointprime} may be replaced by
the integer mean with weight $\Lambda$ at cost $o(1)$, by
the prime number theorem, the near constancy of $\log p$
on the dyadic interval and the negligible mass of prime powers
of exponent at least two.

Expand the product using two independent samples $y,y'$ in
\eqref{eq:step}, with residues $z,z'$. Write $v=b+ru$ and
$v'=b'+su'$ with $b\in[r]$, $b'\in[s]$ the prescribed
residues of $-z,-z'$. The weights $K_r,K_s$ pay exactly for
these substitutions. The lengths in $u,u',p$ are
$Q,N/s,Q$, each between $Q/2$ and $2Q$. Absorbing the
maps $x\mapsto b+rx,b'+sx$ into the two lists of bounded
functions, the other forms are precisely
\[
                   u+h_jp,\qquad u'+h_jp\quad(1\le j\le k).
\]
In particular there is no coefficient depending on the pair
left in these forms.

Expand the residue factors in characters of the three variables
modulo $m$. The cutoffs and characters on $u,u'$ can be put on
the two factors with $h_1=0$. The time multipliers depend
continuously on $p/Q$, with a common modulus of continuity
since $t/N,t'/N\in[1,10]$ and $s/r\in J$. Approximate them
to arbitrary fixed precision by step functions on a fixed
partition of $[1,2]$. Both nonnegative weights $\Lambda$ and
$\Lambda_w$ have means tending to one here for each fixed $w$,
so the cost in limit superior is bounded by a constant times
the precision, independently of $w,r,s$.

Embed the boxes in a prime field of size between $C_1Q$ and
$2C_1Q$ with $C_1$ sufficiently large in terms of $k,\mathbf h$.
Use centered representatives, extend the functions by zero
off their possible ranges and keep the three cutoffs. On the
supported boxes there is no wraparound, and changing from
normalized boxes to group averages costs bounded factors.
Distinguish $p$ and eliminate the $2k$ other forms, using
the Cauchy--Schwarz argument above with order raised to
$l=\max(2k,4)$. The character on $p$ cancels on supported
cubes since $l\ge2$. For a piece of the partition write the
restricted weight as a difference of two prefix restrictions
in the same group. Their endpoints are comparable to $Q$.
Equation \eqref{eq:ttprime} and the triangle inequality
therefore control the error. This argument is uniform in both
samples. Integrate over the two time windows of mass $\log 10$
and then let the approximation error tend to zero. The
result is \eqref{eq:sieved}, with the limit in $N$ taken for
each pair before the bound independent of the pair is used.
\end{proof}

It remains to compare the limits of the left-hand averages
for pairs that have similar ratios. We will first do this
with all functions replaced by bounded nilsequences. The
prime variable has already been disposed of. Hence in this
comparison $w$ can be held fixed however long is needed.

\section{Exceptional ratios for two polynomial orbits}
\label{sec:orbits}

Consider two words on a box of length comparable to $N$. We
will evaluate one of them on progressions $v+h_jrp$ and the
other on $v'+h_jsp$. The starting points $v,v'$ are independent.
The common variable $p$ might preserve a correlation between
two oscillating parts. We show that, at any prescribed precision,
only finitely many ratios $s/r$ need to be excluded for this reason.
The uniformity we need is in the list of ratios. All limits in $N$
will still be taken separately for fixed integers $r,s$.

\subsection{Polynomial orbits and residue classes}

We use nilmanifolds $G/\Gamma$ with $G$ a connected simply
connected nilpotent Lie group and $\Gamma$ a discrete cocompact
subgroup. Haar measure on a nilmanifold is normalized to mass
one. A polynomial map on $\Z^a$ has polynomial coordinates in
exponential coordinates, of bounded degree in the families
under consideration. This convention can be used in the
quantitative Leibman theorem. Indeed the changes to and from
Mal'cev coordinates are polynomial by the finite
Baker--Campbell--Hausdorff formula and triangularity. Use a
rational Mal'cev basis adapted to the lower central series.
Repeating each level of that series $D_0$ times, where $D_0$
bounds the coordinate degrees in this basis, gives a filtration
for which the map is polynomial by \cite[Lemma 6.7]{GT}.
Integer affine substitution preserves bounded degree. Products
of a fixed number of such maps and conjugation by a constant
element preserve a degree bound, by the same formula.

We use \cite[Theorem 8.6]{GT} in the corrected form
\cite[Section 3]{GTerr}. On a cube of side $M\to\infty$, if a
polynomial orbit on a fixed nilmanifold fails equidistribution
at a fixed positive tolerance in the Lipschitz test norm,
there is a nonzero horizontal character of bounded size whose
composition with the polynomial has bounded $C^\infty$ norm
at scale $M$. In particular only finitely many characters are
possible. A horizontal character lifts to a real homomorphism
on $G$ integer-valued on $\Gamma$. For the real polynomial
of its composition the estimate means that every coefficient
of positive total order $j$ in the multivariate binomial basis
is within $O(M^{-j})$ of an integer. We use this assertion
only on cubes with all side lengths equal, in dimensions two
and three. We may decrease the tolerance to meet the
rationality bound on the fixed Mal'cev basis.

Here is a useful change of coordinates. If the cube is given
by $\mathbf n=q\mathbf v+\mathbf b_N$ with $q$ fixed,
$\mathbf b_N$ integral of size $O(N)$ and $M\asymp N$, the
estimate implies that after multiplication by a fixed positive
integer the original polynomial has every positive-order
monomial coefficient of order $j$ within $O(N^{-j})$ of an
integer. To see this, split off the integer parts nearest
the binomial coefficients of the polynomial in $\mathbf v$.
In the polynomial with these integer coefficients, substitution
of $(\mathbf n-\mathbf b_N)/q$ only introduces denominators
dividing a fixed power of $q$ times a fixed factorial.
An error of order $l\ge j$ contributes $O(N^{-l}N^{l-j})$
at order $j$ after translation. Conversely coefficient bounds
in monomials imply the corresponding binomial bounds after
clearing fixed denominators. Constants in these assertions can
depend on $q$ and the comparability constants for $M,N$.
The original bound on the size of the character on the cube
does not involve those parameters.

Call a sequence of orbits $g_N(\mathbf n)\Gamma$ \emph{totally
equidistributed at scale $N$} here if the orbits become Haar
distributed on every box with fixed rational endpoints in
$\mathbf n/N$ and nonempty interior, in every fixed class
modulo every fixed integer. A zero-dimensional orbit space is
allowed. We use the following qualitative decomposition, with
a proof to specify the simultaneous choices of classes and
scales. The descent is closely related to the one used for a
single variable in \cite[Section 8]{E}.

\begin{lem}\label{lem:decompose}
Let $g_N(v,n)$ be polynomial maps of bounded degree to $G$ and
let $F_N$ be uniformly bounded and uniformly Lipschitz on
$G/\Gamma$. On a subsequence there is a fixed modulus $b$
such that, in each class of $(v,n)\bmod b$,
\begin{equation}\label{eq:decompose}
 F_N(g_N(v,n)\Gamma)=
  F^*(v/N,n/N,g_N^*(v,n)\Gamma^*)+o(1)
\end{equation}
uniformly on compact boxes in the normalized variables.
The function $F^*$ is continuous. The polynomial orbit on
$G^*/\Gamma^*$ is totally equidistributed at scale $N$.
The data on the right may depend on the class. Each such
orbit is defined and totally equidistributed on the full
two-variable domain.
\end{lem}
\begin{proof}
Use induction on the dimension. Extract a uniform limit of
$F_N$ by compactness. The result follows directly if the
original orbit is totally equidistributed, including the
case of dimension zero. Otherwise, after passing to a
subsequence, there is a failure at fixed tolerance on some
fixed class and box. We can take a square by subdivision
and then a Lipschitz test by approximation. On the grid
in the class, the two side lengths differ by at most a
bounded amount. Discard a strip of relative size $o(1)$
to get equal sides. The quantitative result just recalled
and extraction give a fixed nonzero horizontal character.

Write it as $l\eta\bmod1$ with $\eta\colon G\to\R$ a
homomorphism mapping $\Gamma$ onto $\Z$, and $l$ a positive
integer. By the change of coordinates above, split
\[
       \eta(g_N(v,n))=U_N(v,n)+V_N(v,n).
\]
Here the coefficients of total order $j$ of $U_N$ are
$O(N^{-j})$, including a bounded constant term, and those
of $V_N$ have a common fixed denominator. The constant term
can be split by taking its integer part. Extract limits of
the coefficients of $U_N(Nx,Ny)$, and fix the coefficients
of $V_N$ modulo one by extraction. Thus $V_N\bmod1$ on
the integer lattice is constant on each class of a fixed
modulus, with the constants independent of $N$.

Choose $a\in\Gamma$ with $\eta(a)=1$. With powers defined
by its one-parameter subgroup, write
\[
         g_N=a^{U_N}g_{0,N}a^{V_N},\qquad g_{0,N}\in H=\ker\eta .
\]
The group $H$ is normal, connected and of smaller dimension,
as is clear in exponential coordinates. Also $H\cap\Gamma$
is a lattice in $H$. Indeed, write $G=K\Gamma$ with $K$
compact. In any representation $h=x\gamma\in H$ with $x\in K$
and $\gamma\in\Gamma$, the integer $l'=\eta(x)$ ranges over
a finite set, and $h=(xa^{-l'})(a^{l'}\gamma)$ with the first
factor in a fixed compact subset of $H$ and the second in
$H\cap\Gamma$.
On a class where $V_N=\beta\bmod1$ we have
\[
              g_N\Gamma
          =a^{U_N+\beta}(a^{-\beta}g_{0,N}a^\beta)\Gamma.
\]
The map inside the parentheses is a polynomial into $H$,
defined on all of $\Z^2$, with a fixed degree bound. The
left translation converges uniformly on compact boxes as a
function of the two normalized variables. This leaves a
continuous observable on the product of such a box and
$H/(H\cap\Gamma)$. Apply the induction to the orbit in $H$.
More explicitly, the induction performs a decomposition of
the orbit and its left translations. It works at once for
every continuous observable with continuous dependence on
the two normalized variables, since in each step the new
translation converges uniformly on compact sets. There are
only finitely many branches. Take a common subsequence and
the least common multiple of their moduli. This proves the
claim.
\end{proof}

Total equidistribution implies that for every nonzero horizontal
character $\xi$,
\begin{equation}\label{eq:unbounded}
                  \|\xi\circ g_N\|_{C^\infty[N,N]}\to\infty .
\end{equation}
Here the norm is the maximum over positive orders $j$ of
$N^j$ times the corresponding coefficient distances to $\Z$
in the binomial basis. A bounded subsequence would give a
character varying arbitrarily little on a sufficiently small
fixed square in the normalized coordinates, since the integer
parts of the binomial coefficients contribute integers.
This contradicts its zero Haar integral after exponentiation.
The same observation applies to every nonzero integer multiple
of $\xi$.

\subsection{Two independent starting points}

The following comparison uses horizontal characters in a way
related to the use of K\'atai's criterion on nilmanifolds
in \cite[Sections 6--7]{FH}. The two polynomial maps can be
different. The ratio may have arbitrarily large numerator and
denominator. We state the order of the limits explicitly.

\begin{lem}\label{lem:ratios}
Let $g_{1,N}(v,n)\Gamma_1$ and $g_{2,N}(v',n')\Gamma_2$ be
totally equidistributed at scale $N$, with degrees bounded.
Pass to a subsequence as specified in the proof. For fixed
$r,s\ge1$ with $s/r\in J$, use integer points in the box
\begin{equation}\label{eq:box}
               0\le v,v'<N,\qquad N/r\le p<2N/r .
\end{equation}
One may fix a residue class in each variable modulo any
integer fixed for this pair. The orbit values are
\begin{equation}\label{eq:orbits}
          g_{1,N}(v,rp)\Gamma_1,\qquad g_{2,N}(v',sp)\Gamma_2 .
\end{equation}
Consider tests of \eqref{eq:orbits} and of the three real
coordinates
\[
                          (v/N,v'/N,rp/N).
\]
Fix a uniformly bounded equicontinuous family of such tests
on the compact product space, and let $\eps>0$. There is a
finite set of rational ratios with the following property.
For every fixed pair
outside this set of ratios and every such choice of classes,
the normalized average in the classes changes by at most
$\eps$ in limit superior when the two orbit values are
replaced by independent Haar points. The finite set is
independent of the moduli and classes.
\end{lem}
\begin{proof}
First take a diagonal subsequence. For every pair of
horizontal characters $\xi_1,\xi_2$, with fixed real lifts,
write $P_N(v,n)$ and $Q_N(v',n')$ for their compositions
with the respective polynomial maps. For all integers
$r,s,b\ge1$ extract limits in $[0,\infty]$ of
\[
 \max_{|\alpha|>0} N^{|\alpha|}
  \big\|\operatorname{coeff}_{\alpha}
     \big(b(P_N(v,rp)+Q_N(v',sp))\big)\big\|_{\R/\Z}.
\]
We use ordinary monomials in $(v,v',p)$ up to the common
degree bound. All choices form a countable set. Thus if
one of these quantities is bounded on a further subsequence,
it is bounded eventually on the chosen subsequence.
This permits the comparison of obstructions obtained at
different pairs.

Approximate the tests uniformly by a finite list, freeze the
real parameters on a fixed subdivision of the normalized
box, and approximate the tests on the nilmanifolds by
Lipschitz functions. Make the total approximation cost less
than $\eps/4$ in each average. A failure gives a persistent
discrepancy at a positive tolerance on a sub-box, which has
side lengths fixed fractions of the original ones. Pass to
a common modulus $q$ in the three variables, subdividing
classes if necessary. In coordinates on the grid of spacing
$q$, fill the sub-box with cubes of equal side
$\lfloor c_\eps N/(rq)\rfloor$ for $c_\eps$ sufficiently
small. The leftover proportion is arbitrarily small since
$r\ge1$. For this fixed pair and modulus the sides go to
infinity. Some cube must have a discrepancy bounded below
by a fixed positive constant along a subsequence.

On the product nilmanifold the corrected three-variable
theorem of Green and Tao now gives a nonzero pair
$(\xi_1,\xi_2)$ from a \emph{fixed finite list}, independent
of $r,s,q$. The translated maps on the grid have the same
degree bound. In the change back to the original variables,
the grid origins are integral of size $O(N)$ and the side
length is comparable to $N$ for each fixed $r,q$.
Consequently for some integer $b$ fixed for this pair and
modulus, the coefficient estimate in the first paragraph
holds with a finite bound. The bound and $b$ may depend
on $r,s,q$. Only the list of characters must be uniform.

If the same pair of characters occurred at two distinct
positive ratios, consider the coefficients in the original
two maps. Those involving $v$ or $v'$ occur in only one
polynomial. Up to a fixed nonzero integer multiple they
are within $O(N^{-j})$ of integers at total order $j>0$,
by removing the fixed powers of $r$ or $s$ as part of the
multiple. For the pure powers $n^j,(n')^j$ write the two
coefficients as $\alpha_{j,N},\beta_{j,N}$. The combinations
tested at the two pairs are
\[
  r^j\alpha_{j,N}+s^j\beta_{j,N},\qquad
  (r')^j\alpha_{j,N}+(s')^j\beta_{j,N}.
\]
Their matrix has nonzero integer determinant because
$s/r\ne s'/r'$. Both estimates hold on the same subsequence.
Eliminating by the determinant gives the separate coefficient
bounds up to integer multiples. Taking a common multiple
over positive orders and changing back to binomial
coordinates contradicts \eqref{eq:unbounded} for at least
one orbit. Thus each of the finitely many pairs of characters
allows at most one exceptional ratio. This proves the lemma.
\end{proof}

For clarity about its use, the lemma allows averaging over
a class of very small fixed relative size. The cube on that
class can be correspondingly small relative to $N$. The
precision of each rational approximation may deteriorate
with that relative size. This has no effect on the number
of possible horizontal characters, which is determined
before the change of grid.

\section{Comparing the sieved averages}\label{sec:comparison}

We need Lemma~\ref{lem:ratios} for arbitrary bounded readings,
after averaging the dilations. A single approximation in
Gowers norm would leave an error depending on the residue
moduli. We use two approximations. One may depend on all the
moduli in a finite calculation. The other will be fixed before
the distributions of the two steps are varied.

\subsection{Two approximation levels}

A nilsequence of bounded complexity below has the form
$F(g(n)\Gamma)$, on a member of a fixed finite list of
nilmanifolds, with a fixed degree bound, $|F|\le1$ and a
fixed Lipschitz bound in fixed smooth metrics. The polynomial
coefficients are unrestricted. Finite products on product
manifolds, conjugation and convex combinations preserve bounded
complexity for a fixed number of inputs. So does projection
of a bounded linear combination onto the unit disk. We use
$L^2$ norms for normalized counting measure.

\begin{lem}\label{lem:approx}
Let $J_N$ be integer intervals of length comparable to $N$,
let $l\ge4$ be fixed, and let $f_{j,N}$ be a fixed finite list
of disk-valued functions on $J_N$. After extraction there are
nilsequences $g_{j,h,N}$ of bounded complexity for each
fixed $h$ such that for each $j$,
\begin{align}
 \lim_{h\to\infty}\limsup_N
         \|f_{j,N}-g_{j,h,N}\|_{U^l(J_N)}&=0, \label{eq:uweak}\\
 \lim_{h,h'\to\infty}\limsup_N
         \|g_{j,h,N}-g_{j,h',N}\|_{L^2(J_N)}&=0. \label{eq:lstrong}
\end{align}
\end{lem}
\begin{proof}
For each infinite subsequence $S$ let $E(S)$ be the infimum
of
\[
              \liminf_{N\in S}\sum_j\|f_{j,N}-g_{j,N}\|_2^2
\]
over families of bounded complexity on that subsequence.
Passing to a subsequence can only increase this infimum,
since a family on a smaller set can be extended by zero.
At stage $h$ choose a family within $1/h$ of the current
infimum, and extract a subsequence on which the sum converges
to its lower limit $e_h$. Repeat on the new subsequence.
On a diagonal, $e_h\to E_\infty$, the increasing limit
of the successive infima. Every family of bounded complexity
on any further subsequence of the diagonal has error in
limit inferior at least $E_\infty$.

The arithmetic mean of two chosen families is admissible.
The parallelogram identity gives
\[
 \limsup_N\sum_j\|g_{j,h,N}-g_{j,h',N}\|_2^2
                 \le2e_h+2e_{h'}-4E_\infty.
\]
This proves \eqref{eq:lstrong}. If \eqref{eq:uweak} failed,
for arbitrarily large fixed $h$ there would be a subsequence
with a residual of $U^l$ norm bounded below independently of
$h$. Apply the interval inverse theorem of Green, Tao and
Ziegler \cite[Conjecture 1.2 and Theorem 1.3]{GTZ} to that
residual divided by two, after translating the interval.
It gives a nilsequence with correlation bounded below in
modulus by a positive constant independent of $h$. Their
linear orbits $a^n x$ are polynomial in our convention.
After conjugation and rotation we may take a positive real
lower bound for the real part of the inner product. Add
a sufficiently small fixed multiple of this nilsequence
to that component and project to the closed disk. Expanding
the square gives a fixed decrease of the error, and projection
cannot increase distance to a point of the disk. For large
$h$ this contradicts the lower bound $E_\infty$ on the
subsequence. This proves both assertions.
\end{proof}

\subsection{A deterministic comparison}

Fix $w$ as in Proposition~\ref{prop:sieved}. Let $N\to\infty$
be divisible eventually by each fixed integer. Take arbitrary
sequences $z_N,z'_N\in\bZ$, $T_N,T'_N\in[1,10]$, and two lists
of disk-valued functions $f_{j,N},f'_{j,N}$ on the integers.
Use the same $m,a,\psi,h_j$ as in \eqref{eq:step}. Define
\begin{align}
 B_{d,N}(p)&=\E_{v\in[N]}K_d(z_N+v)\,
 a(T_N N/(dp))\,\psi((dp)^{-1}(z_N+v))
              \prod_j f_{j,N}(v+h_jdp),                              \notag\\
 H_{r,s,N}&=\E_{N/r\le p<2N/r}
             \Lambda_w(p) B_{r,N}(p)\overline{B'_{s,N}(p)} . \label{eq:H}
\end{align}
The primed factor uses the primed data. As before the inverse
factor is zero off the units modulo $m$. The mean in $p$ is
an integer mean. We only require \eqref{eq:H} for $r,s\mid N$
with $(rs,m)=1$ and $s/r\in J$.

\begin{lem}\label{lem:det}
Suppose $H_{r,s,N}\to H_{r,s}$ for every fixed pair as above.
For independent draws from any two sequences of laws admissible
at the same $(x,u)$, we have
\begin{equation}\label{eq:Hdiff}
                   \E|H_{r,s}-H_{r',s'}|\longrightarrow0.
\end{equation}
\end{lem}
\begin{proof}
For fixed pairs we have taken the limit in $N$ before drawing
from the distributions. In particular the indices of the
distributions do not have to be related to $N$.

\subsect{Bounded complexity}
Suppose first the two lists are nilsequences of bounded
complexity. Extract a subsequence with the nilmanifolds
fixed, using the finite lists. Extract limits of
$z_N,z'_N,T_N,T'_N$.
In the variables $(v,n)$ write $\prod_j f_{j,N}(v+h_jn)$
as a polynomial nilsequence on a product manifold. Apply
Lemma~\ref{lem:decompose} to this product and its primed
counterpart in $(v',n')$. For each of the finitely many
resulting pairs of orbits make the extraction of
Lemma~\ref{lem:ratios}. This leaves the scalar limits $H_{r,s}$
unchanged.

Fix a precision. Substitute $n=rp,n'=sp$ and consider the
average defining $H_{r,s,N}$ on the box \eqref{eq:box}. Split
into classes modulo a fixed common multiple $b$ of the two
decomposition moduli, $m$ and all primes below $w$. Also
impose $v=-z_N\bmod r$ and $v'=-z_N'\bmod s$. For each
fixed $r,s$ the residues involved stabilize by extraction.
The weights $K_r,K_s$ make these last two restrictions
normalized averages. On each class
Lemma~\ref{lem:ratios} permits replacement by independent
Haar points at the given precision, outside finitely many
ratios. The real parameters of the two observations range
over compact sets since $n/N=rp/N\in[1,2]$ and
$n'/N=(s/r)rp/N\in[1/2,4]$. The time multipliers have a common
modulus of continuity. Thus the lemma applies to one
equicontinuous family. The weight $\Lambda_w$ is bounded at
this fixed $w$. Any error in the normalized classes is
multiplied by at most $\|\Lambda_w\|_\infty$ on recombination.

After the Haar replacements, the averages in the real
variables converge to Riemann integrals and the residue
classes have their natural densities. Once $(rs,b)=1$,
the last two restrictions on $v,v'$ have no effect on
their residues modulo $b$, by the Chinese remainder theorem
applied separately to the two variables. The residue of
$p$ may be replaced as summation variable by that of $rp$
modulo $b$. The weight $\Lambda_w$ is unchanged and $sp$
has residue $(sr^{-1})(rp)$. Hence the resulting expression
depends continuously on $s/r$ and only on $sr^{-1}\bmod b$
in the residue variable. To see this directly, its three
real variables of integration are uniform on $[0,1],[0,1]$
and $[1,2]$, respectively. With the third variable $y$,
the two steps enter as $y,(s/r)y$.

Both admissible sequences eventually avoid all the exceptional
ratios and prime factors of $b$. They have the same limiting
real ratio and the same ratio modulo $b$. Taking the precision
arbitrarily small gives \eqref{eq:Hdiff} in this case.

\subsect{An approximation for each fixed pair}
Choose $J_N=[-c_1 N,c_1 N]\cap\Z$ with
$c_1>2+4\max_j|h_j|$. Apply Lemma~\ref{lem:approx} to both
lists on the same subsequence at order $l=\max(k,4)$.
Write $H^{(h)}_{r,s,N}$ for the result with the approximants
at level $h$ and extract limits $H^{(h)}_{r,s}$ for all
levels and fixed pairs. For each fixed pair,
\begin{equation}\label{eq:fixedH}
                    \lim_{h'\to\infty} H^{(h')}_{r,s}=H_{r,s}.
\end{equation}

Indeed telescope the product of the readings. In a term
with an error on the first list, keep the second average
as a bounded function of $p$ and put $n=rp$. The restriction
$r\mid n$ is absorbed into a function of $n$ at a cost allowed
to depend on $r$. The starting congruence and residue factor
are periodic in $v,n$ and can be expanded into finitely many
characters. Keep all step cutoffs and the time weight on $n$.
For an error on the second list take $n=sp$ instead. Its
interval has length comparable to $N$.

Embed in a prime field of sufficiently large size comparable
to $N$, with zero extensions as in Section~\ref{sec:common}.
The distinguished form is $v+h_j n$ in the relevant copy.
The other $k$ forms, including $n$, are independent of it
one at a time. The starting cutoff and character can be
placed on the factor with $h_1=0$ if that factor is not
distinguished. If it is distinguished, approximate the cutoff
of $v$ by a trigonometric polynomial of bounded degree in
the normalized field representative to arbitrary fixed
precision in mean absolute value. For example, convolution
of the corresponding interval on the circle with a Fej\'er
kernel gives this uniformly for intervals, by the bound
$2|u|$ for the measure of the symmetric difference with a
translate by $u$. The discrete error has the same bound in
limit superior by Riemann summation at fixed degree.
All factors here are bounded for the given pair. Each
remaining linear phase on the distinguished factor cancels
on supported cubes of order at least two, since its support
lies in $J_N$ in a group chosen large enough. Apply the
Cauchy--Schwarz estimate of Section~\ref{sec:common} followed
by \eqref{eq:uweak}. This proves \eqref{eq:fixedH} with no
uniformity in $r,s$.

\subsect{A common approximation for distributions of pairs}
Compare levels $h,h'$ now. Put
$e_{j,N}=|g_{j,h,N}-g_{j,h',N}|$ on the first list.
In the corresponding telescoping term take absolute values.
For $r,s\mid N$ the other starting average has modulus at most
one and we may bound the sieve by $\|\Lambda_w\|_\infty$.
The key identity for the remaining weight is
\[
              K_r(z_N+v)=K_r(z_N+v+h_jrp).
\]
After the change $b'=v+h_jrp$, extend the nonnegative sum
to all of $J_N$. For each fixed $p$ this costs at most
$|J_N|/N$ in the normalization. There is now no dependence
on $p$ in that bound. With $\mu$ the marginal law of $r$,
the averaged error is at most
\[
 C_{w,\mathbf h}\,\|e_{j,N}\|_{L^2(J_N)}
 \left(\E_{b'\in J_N}
        \left|\sum_r \mu(r)K_r(z_N+b')\right|^2\right)^{1/2}.
\]
For a fixed finite law the expression inside the parenthesis
tends to $\Gr(\mu)$ uniformly in the translation, by counting
on a period and using \eqref{eq:gcd}. The other list gives
the same bound with the marginal law of $s$. No gcd between
the two entries of the drawn pair has been used.

After taking limits in $N$, it follows from \eqref{eq:lstrong}
that for all sufficiently large $h,h'$,
$\E|H^{(h)}_{r,s}-H^{(h')}_{r,s}|$ is arbitrarily small
uniformly along each admissible sequence. For each finite
distribution separately let $h'\to\infty$ by \eqref{eq:fixedH}.
The resulting bound with $H_{r,s}$ in place of
$H^{(h')}_{r,s}$ is still uniform along the sequence.
Fixing this one $h$, we may use the bounded complexity
case for the two sequences. The triangle inequality and
then arbitrarily small approximation errors prove
\eqref{eq:Hdiff}.
\end{proof}

\subsection{Averaging over the two samples}

\begin{proof}[Proof of Proposition~\ref{prop:main}]
Under \eqref{eq:large}, for fixed $w$ take $N$ as in
Section~\ref{sec:common}. Draw two independent samples from
$\cM$ on $[N,10N]$ normalized by $\log 10$. They supply
the residues, $T_N=t/N$, $T'_N=t'/N$ and the two sets of
readings $f_{j,N}(v)=C_{j,P}(S^v y)$ and their primed copies
in \eqref{eq:H}. The expectation of $H_{r,s,N}$ times
$(\log 10)^2$ is the sieved average in \eqref{eq:sieved}.

Take a subsequential joint limit in law of the countably
many coordinates $H_{r,s,N}$, setting a coordinate to zero
when the pair has yet to occur. Their moduli are bounded
by $\|\Lambda_w\|_\infty$, so the product space is compact
metrizable. Each point of the support of the limiting law
is a limit of a deterministic sequence of sample vectors
along a further subsequence. Indeed any open neighborhood
of this point has positive limiting measure and hence is
attained for arbitrarily large $N$. Apply this with a
shrinking sequence of neighborhoods. Lemma~\ref{lem:det}
therefore applies to every such limit vector $H$. For
two sequences as in \eqref{eq:property}, dominated convergence
and Jensen's inequality give
\[
 \E_{(r,s),(r',s')}
   \left| \E_{\rm law} H_{r,s}
                -\E_{\rm law} H_{r',s'}\right|\longrightarrow0 .
\]
On the other hand, by \eqref{eq:sieved}, for each fixed pair
\[
 \left|(\log 10)^2\E_{\rm law} H_{r,s}
            -|c|^2\Phi(r)\overline{\Phi(s)}\right|\le\delta_w .
\]
Thus the limit superior in \eqref{eq:property} is at most
$2\delta_w/|c|^2$ after conjugation. Its left side involves
only the original phases. We may take $w\to\infty$ even
though the limiting law of $H$ could depend on $w$.
Proposition~\ref{prop:arithmetic} gives \eqref{eq:pret}.
\end{proof}

\subsection{Passing to multiplicative functions}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Use the version with varying multiplicative functions.
Suppose \eqref{eq:corr} stays bounded away from zero in
modulus along a subsequence. Necessarily
\begin{equation}\label{eq:loss}
              \sum_p\frac{1-|\gamma_j(p)|}{p}<\infty
                         \quad\text{for all }j .
\end{equation}
Indeed bound $|g_{j,X}|$ above by keeping just the losses
at valuation one at a fixed finite list of primes. For
integers up to a fixed multiple of $X$, in the limit these
events are independent with probabilities $1/p-1/p^2$.
If the series diverges, extending the finite list makes
the mean modulus arbitrarily small. This transfers to
the forms by injectivity and bounded positive slopes.

For $z\ne0$ let $\ph(z)=z/|z|$ and set $\ph(0)=1$.
Extend $\phi_j(p)=\ph(\gamma_j(p))$ completely multiplicatively.
Choose $Y_X\to\infty$ sufficiently slowly that $Y_X\le\min_j y_j$
and
\[
       \sum_{p\le Y_X,j}\frac{|g_{j,X}(p)-\gamma_j(p)|}p=o(1).
\]
This is possible by the assumed pointwise convergence. Put
\[
 f_{j,X}(n)=\phi_j(S_{Y_X}(n))\,g_{j,X}(R_{Y_X}(n))
                            B_j(R_{y_j}(n)).
\]
These arrays satisfy \eqref{eq:rule}. For a large fixed $W$
multiply them by the corrections
\[
      \prod_{p\le W}
        g_{j,X}(p^{v_p(n)})\overline{\phi_j(p^{v_p(n)})}.
\]
For all large $X$ this restores exactly the factors below
$W$ and at $W$. Between $W$ and $Y_X$ the mean absolute
error, for integers up to a fixed multiple of $X$, is at most
a constant times
\[
          \sum_{p>W}\left(\frac{1-|\gamma_j(p)|}p+\frac1{p^2}\right)
                                                        +o(1).
\]
Indeed telescope the product at primes of valuation one
and pay twice the probability of valuation at least two.
The corrections for $p\le W$ can be made periodic up to
arbitrarily small mean absolute error by capping these
finitely many valuations. The period is fixed, although
the values can vary with $X$. All errors transfer to each
form by injectivity. Choose $W$ and the caps to retain a
nonzero correlation, incorporating the periodic functions
of the forms into the original weight. Proposition~\ref{prop:main}
then gives \eqref{eq:pret} for $\prod_j\phi_j$. The difference
from $\prod_j\gamma_j(p)$ has finite absolute harmonic sum
by \eqref{eq:loss}. This gives the required contradiction.
\end{proof}

\section{Constructing a correlation}\label{sec:construction}

In this section the functions are fixed. We want to realize
a large correlation using the allowed weights. At small primes
we will fit the values of $k-1$ functions by imaginary powers.
The frequency at the last site is already determined by the
required sum of frequencies. The defect at this site is then
controlled by the pretentious distance of the product.

We also give a quantitative lower bound in a special case.
Put $L=\log X$, $R=\log L$, $Y=\max_j y_j$ and
\[
          D_X=\prod_{j=1}^k \min(1,R/\log y_j).
\]
The means $\E_X$ below are for $n$ uniform in $[X,2X]\cap\Z$.

\begin{thm}\label{thm:resonance}
Suppose $k\ge2$, the $g_j$ are completely multiplicative phases
and $\prod_j g_j(p)=1$ at every prime. For $2\le y_j\le Y$ with
$\log Y=o(L/R)$ there are unit-modulus weights for which
\begin{equation}\label{eq:lower}
 \left|\E_X\prod_j g_j(L_j(n)) B_j(R_{y_j}(L_j(n)))\right|
                        \ge(1-o(1))D_X .
\end{equation}
The error is uniform in the phases, which can vary with $X$.
For instance, with $g_1=g_2=\lambda$ and both thresholds equal
to $(\log X)^A$, $A\ge1$ fixed, the lower bound is $A^{-2}-o(1)$.
\end{thm}

For signs, a lower bound for the modulus with complex weights
implies a positive real correlation at least $2^{-k}$ times
as large with binary weights. Expand the product into real and
imaginary parts and use the triangle inequality. Each real
factor in $[-1,1]$ can be realized as the expectation of a sign
using a uniform threshold. Use independent thresholds for the
different sites, keep a suitable realization, and change one
sign if needed. Section~\ref{sec:colours} will remove this
constant loss under \eqref{eq:low}.

\subsection{Fitting small primes}

Take $H=\lceil R^2\rceil$ and $z=L/H^2$. For a completely
multiplicative phase $\phi$ consider the finite Dirichlet
polynomial
\[
            T_\phi(t)=\prod_{p\le z}
                \sum_{h=0}^{H-1}\overline{\phi(p)}^h p^{iht}.
\]
Draw $t$ on $[X^{1/4},X^{1/2}]$ with density proportional to
$|T_\phi(t)|^2$. This uses the principle of Soundararajan's resonance
method \cite[Sections 1--2]{Sound}, weighting frequencies
by a square. The following computation
records exactly what is needed here. For $\log Y=o(L/R)$,
uniformly at primes $p\le\max(Y,z)$,
\begin{equation}\label{eq:diag}
          \E p^{it}=(1-1/H)\phi(p)\ind_{p\le z}
                              +O(X^{-1/2+o(1)}).
\end{equation}
Indeed there are $M=H^{\pi(z)}=X^{o(1)}$ terms indexed by
integers at most $U=\exp(O(Hz))=X^{o(1)}$. For distinct
integers $a,b\le U\max(Y,z)$ the unweighted mean of $(a/b)^{it}$
has modulus $O(U\max(Y,z) X^{-1/2})$ by integration.
The diagonal of the denominator is $M$. For the numerator
one needs $pa=b$, giving coefficient
$\overline{\phi(a)}\phi(b)=\phi(p)$ at $(1-1/H)M$ pairs if
$p\le z$ and at no pairs otherwise. Summing the off-diagonal
bound over at most $M^2$ terms proves \eqref{eq:diag}.

For phases $\phi_j$ and prescribed $t_0$ write
\begin{align*}
 D_j(t;u)&=\sum_{p\le u}\frac{1-\Re(\phi_j(p)p^{-it})}p,\\
 E_0&=\sum_p\frac{1-\Re\big(p^{-it_0}\prod_j\phi_j(p)\big)}p .
\end{align*}
Assume $E_0<\infty$. For $k\ge2$ draw $t_j$ independently as
above with $\phi_j$ for $j<k$, and put $t_k=t_0-\sum_{j<k}t_j$.
Independence gives
\[
 \E\big(\phi_k(p)p^{-it_k}\big)=
 (1-1/H)^{k-1}\ind_{p\le z}\,p^{-it_0}\prod_j\phi_j(p)
                                  +O_k(X^{-1/2+o(1)}).
\]
Consequently
\begin{equation}\label{eq:meanloss}
       \E\sum_j D_j(t_j;y_j)\le E_0-\log D_X+o(1).
\end{equation}
Indeed the errors from $p\le z$ cost $O_k((1+\log R)/H)+o(1)$.
For $p>z$ use Mertens' theorem and $\log z=R-O(\log R)$.
In particular when $Y\le L^K$ there are frequencies of sum
$t_0$, each of size $O_k(X^{1/2}+|t_0|)$, with
$\sum_j D_j(t_j;y_j)=O_{E_0,K,k}(1)$. For $k=1$ simply use
$t_1=t_0$.

If $E_0=0$ and $k\ge2$ we can insist at the same time that
\begin{equation}\label{eq:selected}
       \sum_j D_j(t_j;z)=o(1),\qquad
       \sum_j D_j(t_j;y_j)\le-\log D_X+o(1).
\end{equation}
The expected first sum is $O_k((1+\log R)/H)$.
Condition on this sum being at most $R^{-1/2}$. The discarded
probability is $O_k((1+\log R)/R^{3/2})=o(1/R)$.
Since $-\log D_X=O_k(R)$ and the losses are nonnegative,
the conditional upper bound in \eqref{eq:meanloss} increases
by $o(1)$ at most. This proves \eqref{eq:selected}.

\subsection{A local formula uniform in the prime values}

For local products in correlations of individually pretentious
functions see \cite[Theorem 1.3 and Corollary 1.4]{Klu}.
Here we need uniformity for changing prime-power data supported
on a specified range of primes. For each $j$ let
$H_j$ be a disk-valued multiplicative function with
$H_j(p^a)=1$ for $p>y_j$ and all $a\ge1$. Its values at the
other prime powers may depend on $X$. For $v\in\bZ$ define
$H_j(L_j(v))$ by the finite product of its local factors.
A root in one of the $p$-adic coordinates is a null event.

\begin{lem}\label{lem:local}
Suppose $\log Y=o(L/R)$. For fixed $m$, an $m$-periodic
$|w|\le1$, any interval $I\subset[X,2X]$, and a complex
function $F$ on $[1,2]$ with supremum norm and total variation
bounded by a fixed constant, one has, for every fixed $A>0$,
\begin{align}
 &\frac1X\sum_{n\in I\cap\Z}
           w(n)F(n/X)\prod_j H_j(L_j(n))\notag\\
 &\quad=
 \int_{I/X}F(x)\,dx
 \int_{\bZ} w(v)\prod_j H_j(L_j(v))\,dv+o_A(L^{-A}).
                                                     \label{eq:localformula}
\end{align}
The error is uniform in the indicated functions.
\end{lem}
\begin{proof}
Write $H_j=1*h_j^*$ with $h_j^*=H_j*\mu$, where $\mu$ is
the M\"obius function. Then
$|h_j^*(d)|\le2^{\omega(d)}\ind_{S_Y(d)=d}$, where $\omega$
counts distinct prime factors. Truncate each expansion to
$d\le X^\delta$ with $\delta=1/(100k)$. Put
$Y'=\max(Y,\exp(4k))$ and $\alpha=1/\log Y'$.
The absolute sum at an argument $u$ is bounded by
\[
           Z(u)=\sum_{\substack{d\mid u\\ S_Y(d)=d}}
                               2^{\omega(d)}d^\alpha,
\]
and the tail by $X^{-\alpha\delta}Z(u)$.
For uniform integers up to a fixed multiple of $X$ or for
Haar residues, the $k$th moment of $Z$ is at most
$(\log Y')^{O_k(1)}$ up to a fixed factor. In fact, expanding
the power gives nonnegative coefficients of divisibility
conditions, whose probabilities on the integer prefix are
at most their Haar probabilities. For a Haar valuation $a$
at $p\le Y$, the local sum is at most $(1+2a)p^{a\alpha}$.
The contribution of $a=1$ to the moment is $O_k(1/p)$
since $p^\alpha\le e$. That of $a\ge2$ is $O_k(p^{-3/2})$
since $k\alpha\le1/4$. Multiply over primes.
Each affine argument costs at most a constant by injectivity
on the integers and by the index of $a_j\bZ$ on Haar
residues. H\"older now bounds the total tail on either
side by $O(X^{-\alpha\delta}(\log Y')^{O_k(1)})=o_A(L^{-A})$.

For the truncated sums and each class of $w$, the divisibilities
on the forms specify one residue class or an inconsistency.
The normalized error from counting in a class with the weight
$F$ is $O(1/X)$ by partial summation. The absolute sum of
coefficients is $O((X^\delta\log X)^k)$, using
$2^{\omega(d)}\le\sum_{e\mid d}1$. This error is also
negligible. The densities are exactly the Haar probabilities,
so removing the truncations proves \eqref{eq:localformula}.
\end{proof}

For later use, let $C_p$ denote the integral over $\Z_p$
of the product of these local factors at $p$ without $w$.
Outside a fixed finite set of primes, the forms have distinct
simple roots modulo $p$. Their events of divisibility are
disjoint. The event of valuation exactly one at a given site
has probability $1/p-1/p^2$. Thus
\begin{equation}\label{eq:loglocal}
 \log |C_p|=
 -\frac1p\sum_{j:p\le y_j}\big(1-\Re H_j(p)\big)+O_k(p^{-2}).
\end{equation}
We exclude also $p\le10k$ so that $|C_p-1|\le 2k/p$
justifies the logarithm.

\subsection{The lower bounds}

\begin{proof}[Proof of Theorem~\ref{thm:resonance}]
Take $\phi_j=g_j$, $t_0=0$, and the frequencies from
\eqref{eq:selected}. Use
\[
 B_j(d)=\overline{g_j(d)}d^{it_j},\qquad
 H_j(u)=g_j(S_{y_j}(u))S_{y_j}(u)^{-it_j}.
\]
Then $g_j(u)B_j(R_{y_j}(u))=u^{it_j}H_j(u)$.
On the dyadic interval the product of the powers of the
forms is $\prod_j a_j^{it_j}+O_{\mathbf L,k}(X^{-1/2})$
since $\sum_j t_j=0$. Apply Lemma~\ref{lem:local} with
$w=F=1$. At each fixed prime,
$\phi_j(p)p^{-it_j}\to1$ by the first part of
\eqref{eq:selected}. Thus $C_p\to1$ by dominated convergence,
even at primes of the slopes and determinants. In
\eqref{eq:loglocal} the remainder at each fixed prime where
it applies tends to zero, and the majorant $O_k(p^{-2})$
is summable. Therefore
\[
             \log\prod_{p\le Y}|C_p|
              =-\sum_jD_j(t_j;y_j)+o(1)\ge\log D_X+o(1).
\]
The finitely many excluded primes contribute $o(1)$ on
both sides of the equality. Since $D_X\gg_k L^{-k}$,
the errors in the mean are negligible relative to $D_X$.
This proves \eqref{eq:lower}.
\end{proof}

\subsection{Avoiding local cancellation}

Let $\chi$ and $t_0$ be as in \eqref{eq:pret} and suppose
\eqref{eq:local} holds. Let $S$ be a fixed finite set of
primes containing those dividing the modulus of $\chi$ and
all the exceptions in \eqref{eq:loglocal}. Write $\chi$ on
the units as a product of characters $\chi_p$ of $\Z_p^\times$
for $p\in S$, using the Chinese remainder theorem and allowing
trivial characters. All characters of this group used below
factor through a finite quotient. For $p\in S$ put
\[
           \kappa_p=p^{-it_0}\prod_{\ell\in S,\ \ell\ne p}
                                      \overline{\chi_\ell(p)}.
\]
Write $v_j=v_p(L_j(n))$ and $u_j=p^{-v_j}L_j(n)$ when
$n\in\Z_p$ and the forms do not vanish.

\begin{lem}\label{lem:separate}
For each $p\in S$ we can choose characters $\chi_{j,p}$ of
$\Z_p^\times$ and phases $\beta_{j,p}$ with
\begin{equation}\label{eq:prescribed}
           \prod_j\chi_{j,p}=\chi_p,\qquad \prod_j\beta_{j,p}=\kappa_p
\end{equation}
such that, with Haar probability,
\begin{equation}\label{eq:targetlocal}
     \int_{\Z_p}w_p(n)\prod_j
           g_j(p^{v_j})\beta_{j,p}^{v_j}\chi_{j,p}(u_j)\,dn\ne0.
\end{equation}
For $k\ge2$ we take $w_p=1$. For $k=1$ we can take
$w_p$ to be the indicator of a fixed residue class.
\end{lem}
\begin{proof}
Start with any choices satisfying \eqref{eq:prescribed}.
At a point $n_p$ of \eqref{eq:local} the integrand without
$w_p$ is nonzero and constant on some neighborhood. For
$k=1$ take a residue class in this neighborhood.

Suppose $k\ge2$. Consider
\[
 r=\frac{L_1(n)}{L_k(n)},\qquad
 n=\frac{b_1-rb_k}{ra_k-a_1}.
\]
The inverse is continuous at the image of $n_p$, since
$a_1b_k\ne a_kb_1$. Fix the valuation of $r$ to be that of
$r(n_p)$ and impose a sufficiently precise congruence on its
unit part. The preimage lies in the neighborhood above and
has positive measure by continuity at $n_p$. Integrating
the initial integrand with this extra restriction gives a
nonzero answer.

Write the valuation restriction by Fourier inversion on
$\Z$, and the unit restriction by inversion in the finite
unit group. The indicator is then a superposition of
\[
              \alpha^{v_1-v_k}\xi(u_1/u_k),
\]
with $\alpha\in\T$ and a character $\xi$ of the units.
The integrals and finite sums can be interchanged by
boundedness. Some such multiplier still gives a nonzero
integral. Absorb $\alpha,\xi$ into the first pair of
parameters and their inverses into the last. The products
in \eqref{eq:prescribed} are unchanged, proving the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:converse}]
The third assertion implies the second. For necessity use
Theorem~\ref{thm:main} and factor at each individual prime
to get local nonvanishing. For sufficiency use
Lemma~\ref{lem:separate} and let $w=\prod_{p\in S}w_p$.
Define completely multiplicative phases
\[
             \Theta_j(u)=\prod_{p\in S}
                    \chi_{j,p}\big(u/p^{v_p(u)}\big)
                              \qquad (u\in\N).
\]
At primes outside $S$ their product is $\chi$. For the
frequency selection use
\[
 \phi_j(p)=
 \begin{cases}
    \ph(g_j(p))\overline{\Theta_j(p)},&p\notin S,\\
    \overline{\Theta_j(p)\beta_{j,p}},&p\in S.
 \end{cases}
\]
In particular for $p\in S$ we have $\prod_j\phi_j(p)=p^{it_0}$
by the definition of $\kappa_p$. The terms with $\ell\ne p$
in that definition account for the characters at all
the other primes of $S$.

The numerator in \eqref{eq:pret} dominates each $1-|g_j(p)|$,
so \eqref{eq:loss} holds and $E_0<\infty$ for these $\phi_j$.
Choose the frequencies as in \eqref{eq:meanloss}, with
$\sum_jt_j=t_0$ and
\begin{equation}\label{eq:fitS}
  \sum_jD_j(t_j;y_j)=O(1),\qquad
                 p^{it_j}-\phi_j(p)\to0\quad(p\in S).
\end{equation}
Indeed the expectation of the first sum is bounded and
the expected sum of squared errors in the second condition
is $o(1)$ by \eqref{eq:diag} and the product identity on $S$.
Markov's inequality gives a simultaneous choice. For $k=1$
use $t_1=t_0$, which gives equality at every prime of $S$.

Put
\[
 \begin{split}
 B_j(d)&=\overline{\ph(g_j(d))}\,\Theta_j(d)d^{it_j},\\
 H_j(u)&=g_j(S_{y_j}(u))\,
       \overline{\Theta_j(S_{y_j}(u))}\,S_{y_j}(u)^{-it_j}.
 \end{split}
\]
Then the exact factor is
\begin{equation}\label{eq:exactfactor}
 g_j(u)B_j(R_{y_j}(u))
 =|g_j(R_{y_j}(u))|\,u^{it_j}\Theta_j(u)H_j(u).
\end{equation}
The first modulus on the right can be replaced by one in
mean absolute error $o(1)$ by \eqref{eq:loss}, injectivity
and $\sum_{p>y_j}p^{-2}=o(1)$. On the dyadic interval,
\[
 \prod_j L_j(n)^{it_j}
       =\left(\prod_j a_j^{it_j}\right)n^{it_0}
                       +O_{\mathbf L,k,t_0}(X^{-1/2}).
\]

Apply Lemma~\ref{lem:local} with $F(x)=x^{it_0}$ and with
the weight $w(n)\prod_j\Theta_j(L_j(n))$. This weight is
approximable in mean by periodic functions to any fixed
precision, both on the integers and on Haar residues.
Indeed cut off the finitely many valuations at primes in
$S$ at a fixed large height, using zero when any cutoff is
exceeded. The remaining unit parts are needed to fixed
precision only. Thus we obtain an $o(1)$ error by taking
the precision arbitrarily small after the limit in $X$.

The Haar integral, denoted by $J_X$, splits over primes.
At $p\in S$, once $\min_j y_j\ge p$, the local integral
has the form \eqref{eq:targetlocal} with $\beta_{j,p}$
replaced by $\overline{\Theta_j(p)}p^{-it_j}$. It tends
to the prescribed nonzero value by \eqref{eq:fitS} and
dominated convergence. At $p\notin S$ it is $C_p$ from
\eqref{eq:loglocal}. The sum of losses in that formula
is bounded by \eqref{eq:loss} and \eqref{eq:fitS}.
It follows that $\liminf |J_X|>0$.
The modulus of the resulting correlation is
\[
                     |J_X|\left|\int_1^2 x^{it_0}dx\right|+o(1),
\]
and $|2^{1+it_0}|=2$ ensures that the integral is nonzero.
This proves the third assertion.
\end{proof}

\section{Fixing the height on moving windows}\label{sec:windows}

We prove Theorem~\ref{thm:harmonic}. The ordinary result gives
a character at some height. To identify that height we use
the entropy argument of Tao and Ter\"av\"ainen and convergence
of multiple averages along the primes. We include the entropy
step for a stationary law since the functions sampled on our
windows can vary.

It is enough to treat $\tau=0$. Replace $g_1(u)$ by
$u^{i\tau}g_1(u)$. This changes the expression with the
external twist to the one without it, up to a constant phase
and an error $O_{\mathbf L,\tau}(1/H)$, since
$L_1(n)^{i\tau}=a_1^{i\tau}n^{i\tau}+O_{\mathbf L,\tau}(1/n)$
for large $n$. The prime product acquires $p^{i\tau}$ and local
nonvanishing is unaffected.

\subsection{From a window to a stationary law}

Assume that the average has a nonzero subsequential limit.
The reduction in the proof of Theorem~\ref{thm:main} applies
on these windows as well. Indeed $H=\log(X/U)+O(1)$, every
fixed residue class has its natural density in the normalized
harmonic mean by partial summation, and for every $d\ge1$
\[
          \sum_{\substack{U<n\le X\\d\mid n}}\frac1n
                    \le\frac{1+\log(X/U)}d .
\]
For the inequality, separate the first multiple and integrate
over the remaining range in units of $d$. The same bound up
to a fixed factor holds for $d\mid L_j(n)$ with $L_j(n)>0$,
by injectivity, $L_j(n)\asymp_{\mathbf L} n$ there and the
corresponding enlarged interval for $L_j(n)$. Thus the
valuation-one test still gives \eqref{eq:loss}, and the
tails and periodic approximations in that proof have the
same bounds. We obtain arrays satisfying \eqref{eq:rule}
with a nonzero limiting harmonic correlation, after a further
extraction and change of periodic weight. It suffices to
prove \eqref{eq:pret} for their product $\Phi$ with $t_0=0$.

There must be dyadic intervals $[Y,2Y)$ with $Y\to\infty$
on which an ordinary sum over a subinterval has modulus
$\gg Y$. Indeed split $(U,X]$ into its intersections with
these intervals. There are $O(1+H)$ pieces and, on one such
piece, partial summation bounds the absolute harmonic sum by
a constant times the largest absolute ordinary subsum divided
by $Y$. The pieces below any fixed cutoff have bounded total
harmonic mass. This gives the claim by choosing the cutoff
to grow sufficiently slowly. Label the arrays on the selected
subsequence by $Y$ instead of $X$. The fixed-prime rule is
unchanged. Proposition~\ref{prop:main} gives \eqref{eq:pret}
for $\Phi$ with some $\chi,t_0$.

Return to the full windows. As in Section~\ref{sec:recovery}
we can use shifts $0=h_1<h_2<\cdots<h_k$ after relabeling.
Indeed the change $n'=An+h$ for a fixed translation $h$
inserts a fixed progression, changes $1/n$ to $A/n'$ up
to a summable error and changes the logarithmic length by
$O(1)$, trimming a bounded initial segment if necessary.
Pass to a limit of the periodic weights modulo the new
period $m$. Sample with probabilities $1/(nH)$ on the
resulting windows, using the changed variable and its
window normalization. Take a weak limit of the laws of
\[
           (n,(f_{j,X}(n+i))_{j,\,i\in\Z})
                      \quad\text{in }\bZ\times(\D^k)^\Z ,
\]
using zero on nonpositive inputs. Denote the coordinates
by $z,(X_{j,i})_{j,i}$. The marginal of $z$ is Haar.
The simultaneous shift $S$ increasing $z$ by one and
shifting all the sequences by one preserves the law,
since the change of weights and endpoints costs $O(1/H)$.
For a periodic $\psi$ of period $m$ with $|\psi|\le1$,
we have
\[
                  c=\E\psi(z)\prod_j X_{j,h_j}\ne0 .
\]
Write $d$ for a common multiple of $m$ and the modulus of
$\chi$. For each fixed prime $p\equiv1\bmod d$,
\begin{equation}\label{eq:mark}
       \Phi(p)c=\E K_p(z)\psi(z)\prod_j X_{j,ph_j}.
\end{equation}
Indeed substitute $n'=pn$ in the sum for the left side
using \eqref{eq:rule}. The factor $p$ pays for the changed
harmonic weight, $\psi(pn)=\psi(n)$, and replacing the
dilated window by the original one costs $o(1)$ for fixed $p$.

\subsection{Deleting the mark in a prime harmonic mean}

Put $a(p)=\E\psi(z)\prod_j X_{j,ph_j}$. We show that
\begin{equation}\label{eq:logerror}
   \sum_{\substack{p\le Y\\p\equiv1\bmod d}}
      \frac{|a(p)-\Phi(p)c|}p=o(\log\log Y).
\end{equation}
The argument follows \cite[Proposition 3.5 and Theorem 3.6]{TTlog}.
For a finite alphabet, replace the real and imaginary parts
of each letter by random signs with those conditional means,
independently over parts and letters given the sample.
The resulting complex letters $V_{j,i}$ have modulus at most
$\sqrt2$. The extension is stationary and the expectations
in $a(p)$ and \eqref{eq:mark} are unchanged by conditional
independence.

Take $P=2^b$ larger than $d$, and an integer $B>1+2h_k$.
Let $W_b$ be the word of all components of $V$ on $[BP]$
and let $Z_b$ be $z$ reduced modulo the least common multiple
of $d$ and the primes below $P$. Use Shannon entropy in nats
and put
\[
 e_b=\frac{\mathrm H(W_b\mid Z_b)}{BP},\qquad
 I_p=\mathrm I(W_b:z\bmod p\mid Z_b)\quad(P\le p<2P).
\]
The prime residues in this range are independent of one
another and of $Z_b$. Hence
\[
 \sum_{P\le p<2P} I_p
 \ \le\ \mathrm I(W_b:Z_{b+1}\mid Z_b)
 \ \le\ BP(e_b-e_{b+1}).
\]
The first inequality follows from subadditivity for the
conditional entropy of the residues given the word and
$Z_b$. For the second, the two halves of $W_{b+1}$ have
the same conditional entropy given $Z_{b+1}$ by stationarity,
since translation permutes the residue classes. Thus
$\mathrm H(W_{b+1}\mid Z_{b+1})\le2\mathrm H(W_b\mid Z_{b+1})$.

For $p\equiv1\bmod d$ the difference $\Phi(p)c-a(p)$ is,
by averaging shifts, the expectation of
\[
     \E_{v\in[P]}(K_p(z+v)-1)\psi(z+v)
                                \prod_j V_{j,v+ph_j}.
\]
This is a function of $W_b,Z_b,z\bmod p$ bounded by
$3\cdot2^{k/2}$, since at most one $v$ contributes to the
mark. If the last residue is replaced by an independent
uniform residue the expectation is zero. The relative entropy
of the original joint law against this product law is $I_p$.
Pinsker's inequality therefore gives an error $O_k(\sqrt{I_p})$.
By Cauchy--Schwarz and the bound $O(P/b)$ for the number
of primes, the contribution of the block to
\eqref{eq:logerror} is at most
\[
                         O_{k,B}\left(\sqrt{\frac{e_b-e_{b+1}}b}\right).
\]
A second Cauchy--Schwarz inequality and telescoping give
$O_{k,B,d}(1+\sqrt{\log\log Y})$ in total, proving
\eqref{eq:logerror}.

Write $D(Y)=\sum_{p\le Y,\,p\equiv1\bmod d}1/p$.
Since \eqref{eq:pret} gives
$\sum_{p\equiv1\bmod d}|\Phi(p)-p^{it_0}|^2/p<\infty$,
we deduce
\begin{equation}\label{eq:logtwist}
 \frac1{D(Y)}
 \sum_{\substack{p\le Y\\p\equiv1\bmod d}}
                \frac{a(p)}{p^{1+it_0}}\longrightarrow c .
\end{equation}
Here $D(Y)\sim(\log\log Y)/\varphi(d)$.

But the ordinary mean of $a(p)$ on those primes converges.
Apply \cite[Theorem 2.6]{FHsystems}, the progression form
of the multiple convergence theorem along the primes
\cite[Theorem 1.2]{WZ}, to our invertible system with
$X_{j,0}$ at step $h_j>0$ and ones at any unused steps.
Pair the $L^2$ limit with $\psi(z)X_{1,0}$. For $k=1$
the assertion is immediate. Subtract the limiting mean
from $a(p)$. The partial sums of the remainder on these
primes are $o(Y/\log Y)$, so its contribution to
\eqref{eq:logtwist} is $o(1)$ by partial summation.
If $t_0\ne0$, the constant term also contributes $o(1)$
by the prime number theorem in the fixed progression,
since $\int_2^Y x^{-1-it_0}\,dx/\log x$ stays bounded.
This contradicts $c\ne0$. Thus $t_0=0$, proving necessity.

\subsection{One choice of weights for all lower endpoints}

For the converse with $\tau=0$ set
\begin{equation}\label{eq:bottom}
       X_*=\exp\big((\log X)/\log\log X\big),\qquad
           \log\log X_* = R-\log R .
\end{equation}
If $U<X_*$, the mass of the portion below $X_*$ is $O(1/R)$
in the normalized harmonic mean. Moreover $Y=\max_j y_j$
is at most $(\log X_*)^{K+1}$ for large $X$. Carry out the
construction in the proof of Theorem~\ref{thm:converse},
using $X_*$ to choose the frequencies for the given thresholds,
with sum zero. Use its $w$ and its weights on every
piece of $(U,X]\cap[X_*,X]$.

On any interval $I\subset[x,2x]$ with $X_*\le x\le X$,
the product of the imaginary powers is the same constant
$\prod_j a_j^{it_j}$ up to $O_{\mathbf L,k}(X_*^{-1/2})$.
The errors for the cofactor moduli are $o(1)$ in mean with
normalization $1/x$, uniformly by \eqref{eq:loss}.
Lemma~\ref{lem:local} at scale $x$ with $F(u)=1/u$ therefore
gives for the unnormalized harmonic sum on $I$ the value
\[
                   c_X\int_I\frac{dv}v+o(1).
\]
Here $c_X=(\prod_j a_j^{it_j})J_X$ is independent of $I,x,U$.
For the unit characters in $J_X$ we again truncate valuations,
now uniformly for $x\ge X_*$, before letting the truncation
level tend to infinity.
The same local estimates give $\liminf |c_X|>0$. Uniformity
of the error follows from the bound on $Y$ at the smallest
scale. Partitioning from $\max(U,X_*)$ into $O(1+H)$
successive intervals of ratio at most two, and using
$H\to\infty$, gives $c_X+o(1)$ after normalization.
This proves the converse and completes
Theorem~\ref{thm:harmonic}.

\section{Why one site is different}\label{sec:single}

We prove Proposition~\ref{prop:one}. The one-site arguments
in \cite[Section 8, in particular Proposition 8.4]{E} already
treat arbitrary divergent thresholds, including a Gowers
norm formulation. Here we give a direct calculation of the
mean with a fixed multiplicative function. A fixed auxiliary
threshold suffices to separate the cofactor from periodic
tests and the real variable.

\subsection{Averaging the small part first}

Let $B$ be disk-valued and $y\to\infty$. Write $L_1(n)=an+b$.
If $w$ is periodic of fixed period with $|w|\le1$, write
$[w]$ for its mean on a period. For $F$ supported in a
fixed compact subinterval of $(0,\infty)$ with bounded
supremum norm and variation we claim
\begin{align}
 &\frac1X\sum_n B(R_y(L_1(n)))w(n)F(n/X) \notag\\
 &\qquad=
   \E_X B(R_y(L_1(n)))\cdot [w]\int F+o(1).
                                             \label{eq:roughone}
\end{align}
The error is uniform for fixed bounds and support.

It suffices first to show that
\begin{equation}\label{eq:meanzero}
             \frac1X\sum_{m\ge1}B(R_y(m))\psi(m)G(m/X)=o(1)
\end{equation}
if $\psi$ is bounded periodic of fixed period and $G$ has
the same type of bounds as $F$, with $[\psi]\int G=0$.
Indeed subtract the appropriate multiple of
$\ind_{[1,2]}(m/X)$ with constant periodic factor, expanding
$\psi$ into its mean and its centered part. Substitute
$m=an+b$ by taking $\psi$ equal to $w((m-b)/a)$ in the
class $b\bmod a$ and zero elsewhere. Its mean is $[w]/a$.
Take $G(u)=F((u-b/X)/a)$, of integral $a\int F$.
Applying this also to the reference interval for $n$ gives
\eqref{eq:roughone}.

To prove \eqref{eq:meanzero}, fix $W$ above the period of
$\psi$ and let $X\to\infty$, so $W\le y$ eventually.
Group $m=es$ with $e=R_W(m)$, $s=S_W(m)$. The weight $B$
depends only on $e$. Put
\[
 A_u(v)=\sum_{s=S_W(s)}\psi(us)G(s/v),\qquad
                  \Delta_W=\prod_{p\le W}(1-1/p),
\]
where $u$ ranges over units modulo the period. For
$\supp G\subset[c,C]$ the absolute value of
\eqref{eq:meanzero} is bounded by
\[
 \frac1X\sum_{\substack{e\le CX\\R_W(e)=e}}\max_u |A_u(X/e)|
    =\Delta_W\int_0^C\max_u|A_u(1/t)|\,dt+o_W(1).
\]
Away from zero this is Riemann summation in fixed residue
classes with a uniform variation bound at fixed $W$ and
fixed lower endpoint. The cost near zero on both sides is
bounded by a constant times
$\sum_{s=S_W(s)}\min(\epsilon,C/s)$ on $0<t<\epsilon$,
which tends to zero for fixed $W$.

For each $u$, inclusion-exclusion over primes above $W$
gives
\[
          |A_u(v)|\ll \#\{d\le Cv:R_W(d)=d\}.
\]
Indeed for each such squarefree divisor $d$ the sum over
the quotient is $\sum_l\psi(udl)G(dl/v)$, which is $O(1)$
by the zero mean condition and bounded variation, since
$ud$ is a unit modulo the period. The count is $o(v)$
as $W,v\to\infty$, by avoiding any fixed initial list
of primes. For fixed $A>1$ it follows that the integral
with its factor $\Delta_W$ on $W^{-A}\le t\le C$ tends
to zero. Indeed $\Delta_W\ll1/\log W$. For $1/t$ bounded use the
trivial bound, and for $1/t$ sufficiently large integrate
the $o(1/t)$ estimate over logarithmic length $O(A\log W)$.
On $t<W^{-A}$ the contribution is
\[
 \ll W^{-A/2}+
        \Delta_W\sum_{\substack{s=S_W(s)\\s>W^{A/2}}}\frac1s
                    \ll W^{-A/2}+1/A ,
\]
since under the probability $\Delta_W/s$ on such smooth
numbers the mean of $\log s$ is
$\sum_{p\le W}\log p/(p-1)\ll\log W$.
Let $A$ tend to infinity. This proves \eqref{eq:meanzero}.

\subsection{Inserting the multiplicative function}

For the ordinary mean we may suppose $g=g_1$ is pretentious,
by Theorem~\ref{thm:main}. Put
$f(m)=g(m)\overline{\widetilde\chi(m)}m^{-it_0}$ and
$\theta_p=\arg\ph(f(p))\in(-\pi,\pi]$. Then
\[
                \sum_p \frac{1-|f(p)|+\theta_p^2}p<\infty
\]
by \eqref{eq:pret}. For $m=L_1(n)$ and $n$ in any fixed
positive range $[cX,CX]$, in mean absolute error tending
to zero as first $X$ and then $W$ tend to infinity, we may
replace $g(m)$ by
\begin{equation}\label{eq:onesite}
  \widetilde\chi(m) f(S_W(m))m^{it_0}
         \exp\left(i\sum_{W<p\le X}\theta_p/p\right).
\end{equation}
Indeed the moduli and repeated primes in the tail cost
$O_{\mathbf L,c,C}(\sum_{p>W}((1-|f(p)|)/p+1/p^2))$ by
injectivity. For $W>a$ the centered sum
$\sum_{W<p\le X^{1/3}}\theta_p(\ind_{p\mid m}-1/p)$ has second
moment at most $\sum_{p>W}\theta_p^2/p+O_{c,C}(X^{-1/3})$
by expanding and counting in single classes. Larger primes
cost $o(1)$ in mean modulus by Cauchy--Schwarz on
$\sum_{X^{1/3}<p\le C'X}|\theta_p|/p$, taking $C'$ large
enough.

With $W$ fixed, the first two factors of \eqref{eq:onesite}
are approximable by periodic functions in mean by truncating
the valuations as in Section~\ref{sec:construction}.
The power is $(aX)^{it_0}(n/X)^{it_0}+O(1/X)$ on the
given range. Apply \eqref{eq:roughone} with the interval
cutoff included, both for $B$ and for $B=1$. We obtain
the ordinary assertion, removing the lower cutoff $cX$ by
letting $c\downarrow0$.

For the harmonic assertion absorb the external twist as in
Section~\ref{sec:windows}. By Theorem~\ref{thm:harmonic}
it remains to treat \eqref{eq:pret} with $t_0=0$.
Discard $n<X^\delta$ for a fixed $0<\delta<1/2$, at
normalized cost $O(\delta)+o(1)$ whenever the window meets
this segment. Apply \eqref{eq:onesite} on consecutive
dyadic pieces of the rest. The centering sum there at
scale $x\in[X^\delta,X]$ can use the upper endpoint $X$
in place of $x$ at cost $o_\delta(1)$ by Cauchy--Schwarz
and $\sum_{X^\delta<p\le X}1/p=O_\delta(1)$. After the
periodic approximation the factor multiplying $B$ is thus
a common constant times a single periodic function, the
same on every piece. By \eqref{eq:roughone} with the
harmonic weight on each piece, the periodic function may
be replaced by its period mean, with or without $B$.
Summing as in Section~\ref{sec:windows} gives the desired
factorization after letting $W$ tend to infinity and
$\delta$ to zero. The assertion about the supremum follows
by taking $B=1$ for the lower bound.

\section{Recovering all the differences}\label{sec:colours}

We prove Theorem~\ref{thm:colours}. The upper bound uses
the product on primes. The recovery of all differences
uses one frequency, even when we want many different pairs.

\subsection{Invariance of the observed law}

Put $\zeta=\exp(2\pi i/q)$. Fix a possible tuple of messages
and a residue of $n$. The indicator of this event is a
periodic weight times a product of separate cofactor
indicators. The character of $Z$ at
$c=(c_1,\ldots,c_k)\in(\Z/q\Z)^k$ is the product on the
forms of the completely multiplicative functions
$a\mapsto\zeta^{c_j\Omega(a)}$. Their product at a prime
is the constant $\zeta^{\sum c_j}$. If this constant is
different from one, \eqref{eq:pret} fails. For a principal
character and zero height use divergence of the prime
harmonic sum, and otherwise use the fixed-character prime
sum in Section~\ref{sec:question}. Thus by
Theorems~\ref{thm:main} and~\ref{thm:harmonic} the joint
Fourier coefficient on
the event is $o(1)$ unless $\sum c_j=0\bmod q$.
The surviving characters are invariant under common translation.

Fourier inversion and summation over the bounded number
of messages and residues prove the total variation assertion.
In particular the law is at distance $o(1)$ from the law
obtained by adding an independent uniform common translation.
For this translated law, even knowing the original vector,
a proposed word is correct with probability at most $1/q$.
The change in a linear combination is uniform on a subgroup
of size $q/\gcd(q,\sum c_j)$. This proves \eqref{eq:bounds},
also for decoders with independent randomization. The proof
has not divided by the mass of an individual message.

\subsection{One frequency and one partition}

Write $\xi(a)=\zeta^{\Omega(a)}$. Under \eqref{eq:low}, the
one-variable choice \eqref{eq:diag} with $\phi=\xi$ at
scale $X_*$ from \eqref{eq:bottom} gives a frequency
$t\in[X_*^{1/4},X_*^{1/2}]$ such that
\begin{equation}\label{eq:tiny}
             \sum_{p\le Y}\frac{1-\Re(\zeta p^{-it})}p=o(1).
\end{equation}
Indeed the expected contribution up to the corresponding
$z$ tends to zero and the harmonic mass of $z<p\le Y$ is
$o(1)$ since $\log z\sim\log\log X$. Define
\[
 U_j=\xi(L_j(n))\,B(R_{y_j}(L_j(n))),\qquad
                   B(d)=\overline{\xi(d)}d^{it}.
\]
After division by $L_j(n)^{it}$ only the small-prime factor
\[
 H_j(L_j(n)),\qquad H_j(u)=\xi(S_{y_j}(u))S_{y_j}(u)^{-it}
\]
remains. The single-site Haar mean of this factor has
modulus $1-o(1)$ by \eqref{eq:tiny} and \eqref{eq:loglocal}.
Indeed the deviations of each fixed prime power tend to
zero, so the summable remainders and all exceptional local
factors are handled as in Theorem~\ref{thm:resonance}.
Choose $\alpha_j\in\T$ to make the product of this mean
with $\alpha_j a_j^{it}$ real and nonnegative.

On $n\ge X_*$ we have $L_j(n)^{it}n^{-it}=a_j^{it}+o(1)$
uniformly. By Lemma~\ref{lem:local} for the ordinary mean
and the same subdivision as in Section~\ref{sec:windows}
for the harmonic mean, we have under either law
\begin{equation}\label{eq:rotate}
                  \E|\alpha_j U_j-n^{it}|^2=o(1)
                          \quad(1\le j\le k).
\end{equation}
In fact the real part of $\E\alpha_j U_j n^{-it}$ tends
to one. The possible mass below $X_*$ is $o(1)$.

Partition $\T$ into $q$ consecutive half-open arcs of equal
length starting at one. Label the arcs in positive order by
$\Z/q\Z$ and write $A$ for the label map. It satisfies
$A(\zeta^a u)=A(u)+a$. The common point $n^{it}$ becomes
uniformly distributed on $\T$ under either law. To see this,
take a fixed nonzero integer $l$. The ordinary mean of
$n^{ilt}$ is $O_l(1/t+(1+t)/X)$ by integration and summation
of the variation. For the harmonic sum above $X_*$ the integral
of $v^{ilt-1}$ is $O_l(1/t)$ and its sum-integral error is
$O_l((1+t)/X_*)$. These bounds tend to zero. This proves the
claim by the character criterion. Outside a fixed small
neighborhood of the boundaries, \eqref{eq:rotate} ensures
agreement of all $A(\alpha_j U_j)$ with $A(n^{it})$
except on a set of probability $o(1)$. Let the neighborhood
shrink after taking the limit. Thus agreement holds with
probability $1-o(1)$. It suffices for site $j$
to send
\[
                   M_j=A(\alpha_j B(R_{y_j}(L_j(n)))) .
\]
Then $Z_j+M_j$ is constant across the sites with probability
$1-o(1)$, so $M_1-M_j$ gives every desired difference.
To decode, set the first coordinate to zero and use the
recovered differences for the others. On the event of correct
differences an independent uniform translation of the true
word would give success exactly $1/q$ for this decoder, and
$\gcd(q,\sum c_j)/q$ for the linear combination of its outputs.
The total variation assertion therefore gives the same
success probabilities up to $o(1)$ for the original law.
This proves Theorem~\ref{thm:colours}.

For $q=2$ one common bit of ambiguity remains. It affects
every odd product and disappears from every even product.
The threshold in \eqref{eq:low} is sufficient for joint
recovery of the differences. For a fixed power of $\log X$
above this range, \eqref{eq:lower} still gives a positive
correlation for every even product. It does not determine
the optimal success probability there.

\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance with the
mathematical exploration, development and writing of the proofs,
literature searches, internal review and preparation of the
files. The argument is a proposed proof. No independent human
verification is claimed. Formal proofs concerning ordinary
Chowla correlations do not check the extensions in this article.

\end{document}